\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[margin=25mm,top=26mm,bottom=26mm,headheight=14pt,headsep=5mm,footskip=11mm]{geometry}
\usepackage{enumitem,needspace,xcolor,fancyhdr}
\definecolor{ink}{HTML}{1D4655}
\usepackage[colorlinks=true,allcolors=ink,linktoc=all,bookmarksnumbered=true,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Real quadratic class groups and class numbers from two Hecke actions},
  pdfauthor={Qian Feng},pdflang={en}}
\setlist[enumerate]{leftmargin=2.2em,itemsep=2pt,topsep=4pt}
\setlist[itemize]{leftmargin=2em,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[3]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Real quadratic class groups and class numbers\\from two Hecke actions}
\author{Qian Feng}
\date{\normalsize 18 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We give two Hecke-theoretic procedures for recovering ordinary
class-group data in specified families of real quadratic fields.
For a prime \(D>5\) with \(D\equiv1\bmod12\), or a product of two
distinct primes congruent to \(7\bmod12\), selected nonreal coefficient
fields unramified at \(2\) in the weight-one Hecke algebra of level
\(3D\) determine the ordinary class group. For \(D=rs\equiv5\bmod8\),
where \(r,s\ge7\) are distinct primes congruent to \(3\bmod4\),
the dimensions of two finite Hecke kernels on the real two-torsion of
\(J_0(D)\) determine the ordinary class number. We prove simultaneous
semisimplicity on the inert-prime kernel and compute the multiplicities
of the ordinary and ramified characters. When both sets of hypotheses
hold, the constructions yield the same ordinary-character dimension
\(2(h-1)\); the remaining contribution at two is governed by a
fundamental unit.
\end{abstract}

\begingroup
\small
\setcounter{tocdepth}{1}
\tableofcontents
\endgroup

\section{Two ways of reading class characters}\label{sec:intro}

Let \(K=\mathbb Q(\sqrt D)\) have positive fundamental discriminant
\(D>1\). A prime inert in \(K\) has trace zero in a two-dimensional
representation induced from a character of \(K\). There are two
ways to use this fact. In characteristic zero we can isolate a
product of coefficient fields inside a full Hecke algebra. In
characteristic two we can impose the vanishing equations directly
and compute the dimensions of their common kernels. The first
method has to exclude competing Artin representations. The second
has to separate multiplicities and characters ramified at two.
In both methods \(h\) is the order of the ordinary ideal class group.

\subsection{Coefficient fields in weight one}\label{wt-sec:wtstatement}
We study how to recover the ordinary class group of a real quadratic
field from the coefficient fields in a full space of weight-one
modular forms. Theta series give one direction of this correspondence.
Hecke's construction for real quadratic fields uses ray characters
with opposite signs at the two real places \cite{cl}. For imaginary
quadratic fields, the contribution of ideal class characters to a space of
weight-one forms appears, for example, in Duke's work on the dimension
at prime level \cite{duke}. The Artin correspondence describes these
dihedral forms inside a space that can also contain forms with exceptional
projective image \cite{ds,buz}. To recover the group, we must recognize
the forms carrying its characters among all the forms at the same level.

Rohrlich counts a related family of characters of real quadratic fields
in terms of their narrow class numbers \cite[Prop.~9]{roh}. Best et al.\
describe tests for self-twists of individual weight-one newforms
\cite[\S11]{best}. Darmon, Lauder, and Rotger relate overconvergent
generalized eigenforms of weight one to class fields of real quadratic
fields \cite{DLR}; their setting and output differ from the classical
newform coefficient fields used here. We use the full space at level
\(3D\) and select its relevant factors by two properties of their
coefficient fields. They are nonreal and unramified at \(2\). Both
conditions are needed to separate the class-group contribution from
other forms.
At \(3\cdot1129\), the octahedral orbit \(3387.1.c.f\) has coefficient
field \(\mathbb Q(\zeta_8)\), which is nonreal and ramifies at \(2\)
\cite{lmfdb}. The condition at \(2\) excludes this orbit.

For the weight-one construction, \(D\) is either a prime \(q>5\) with \(q\equiv1\pmod {12}\),
or \(D=rs\) for distinct primes \(r,s\equiv7\pmod {12}\). Put \(c_D=1\)
in the prime case and \(c_D=2\) in the product case. Let
\(K=\mathbb Q(\sqrt D)\), let \(A=\mathrm{Cl}(K)\) be its ordinary ideal
class group, and write \(h=|A|\). Set \(N=3D\), let \(\chi_{-3D}\) be the
primitive quadratic character of discriminant \(-3D\), and put
\(S=S_1(\Gamma_0(N),\chi_{-3D})\). For a normalized newform \(f\) in
\(S\), write \(E_f\) for the field generated by all its Fourier
coefficients. Let \(\mathbb T\) be the rational algebra generated on \(S\)
by the operators \(T_\ell\) for primes \(\ell\nmid N\). Let
\(\mathbb T^\circ\) denote the product of the field factors of
\(\mathbb T\) that are nonreal and unramified at \(2\), with the empty
product understood as the zero algebra.
\begin{theorem}\label{wt-thm:introduction-main}
There is an isomorphism of rational algebras
\[
 \mathbb T^\circ \simeq
 \prod_{i=1}^{c_D}\left(\mathbb Q[A]\big/\mathbb Q\!\sum_{a\in A}a\right).
\]
For every odd integer \(m>1\), the number of normalized complex newforms
in \(S\) with \(E_f=\mathbb Q(\zeta_m)\) is \(c_D\) times the number of
characters of \(A\) of exact order \(m\). These newforms account for
all the nonreal coefficient fields unramified at \(2\). In particular
\(\dim_{\mathbb Q}\mathbb T^\circ=c_D(h-1)\), and the multiset of field
factors of \(\mathbb T^\circ\) determines \(A\) up to isomorphism.
\end{theorem}
We prove Theorem~\ref{wt-thm:introduction-main} in
Section~\ref{wt-sec:03-recovery}. In particular,
the selected algebra vanishes exactly when \(K\) has class number one.
Its dimension records the class number, while its cyclotomic factors
record the orders and multiplicities of class characters.
Recovering a finite abelian group from its rational group algebra
is classical \cite{pw}. The arithmetic content here is the
identification of its nontrivial factors inside the full weight-one
Hecke algebra by the coefficient-field criterion.

The auxiliary prime \(3\) supplies a ray character with one finite and
one real place of ramification. Section~\ref{wt-sec:02-forms} determines which
real places occur and identifies the competing dihedral and exceptional
representations. Section~\ref{wt-sec:03-recovery} recovers the group from the
cyclotomic factors and, for prime \(D\), computes the characteristic
polynomial of \(U_3^8\) in terms of the order of a prime above \(3\).

\subsection{Two kernels in characteristic two}\label{mod-sec:modstatement}
Dihedral representations in characteristic two occur in spaces of modular
forms by work of Rohrlich and Tunnell and of Wiese \cite{RT,WieseDih}.
At prime conductor, Kedlaya and Medvedovsky count systems of Hecke
eigenvalues attached to ordinary and ray class characters \cite{KM},
and Taylor relates the dimensions of localized spaces to real points
of modular Jacobians \cite{Taylor20}. At a level divisible by two
distinct odd primes, recovering a class number requires more than a
count of eigensystems. Deo and Medvedovsky determine the big mod-two
Hecke algebras at prime levels \(3\) and \(5\), with particular attention
to the local component at the trivial representation \cite{DM}. Our
setting is the composite level \(D=rs\), and our output is a dimension
formula on the real two-torsion of \(J_0(D)\). One must determine the
multiplicities of the relevant dihedral systems and account for the
common zero eigensystem. We do this for the kernel cut out by the Hecke
operators at inert primes.

Let \(r,s\ge7\) be distinct primes congruent to \(3\bmod4\), with
\(D=rs\equiv5\bmod8\). Write \(K=\mathbb Q(\sqrt D)\), let \(C\) be its
ordinary ideal class group, and put \(h=|C|\). For a fundamental unit
\(\varepsilon\), put \(e=1\) if \(\varepsilon\equiv1\bmod 2\mathcal O_K\),
and \(e=0\) otherwise. Set \(J=J_0(D)\), \(U=J(\mathbb R)^0[2]\),
and let \(P\) be the odd primes \(p\nmid D\) with \(p\le D(r+1)(s+1)\).
We compare two spaces of vectors in \(U\). In the first we impose
\(T_p v=0\) at the inert primes in \(P\). In the second we impose the
same equation at every prime in \(P\). In terms of the usual Hecke
endomorphisms, these spaces are
\[
 V=\bigcap_{\substack{p\in P\\ p\ {\rm inert\ in}\ K}}\ker(T_p|U),
 \qquad
 V_0=\bigcap_{p\in P}\ker(T_p|U).
\]
Write \(n=\dim_{\mathbb F_2}V\) and \(a=\dim_{\mathbb F_2}V_0\).
\begin{theorem}\label{mod-thm:introduction-main}
The odd Hecke operators away from \(D\) act simultaneously
semisimply on \(V\otimes_{\mathbb F_2}\overline{\mathbb F}_2\), and
\[
                  n-a=2(h-1)+2eh .
\]
In particular \(h\) is the largest odd divisor of \(n-a+2\).
The eigenspaces indexed by nontrivial ordinary class characters have
total dimension \(2(h-1)\). Those indexed by characters of exact order
five have total dimension \(2(|C[5]|-1)\).
\end{theorem}
We prove Theorem~\ref{mod-thm:introduction-main} in
Section~\ref{mod-sec:02-kernel}. Subtracting \(a\) removes the common
zero eigensystem at composite level. Each remaining eigenspace is
indexed by a ray class character together with its inverse. The two
characters index the same space. Ordinary pairs contribute four
dimensions each, while pairs ramified at two contribute two each.
Consequently \(n-a+2=2(1+e)h\). The class number \(h\) is odd, and
\(1+e\) is either one or two, so taking the odd part recovers \(h\).

The proof has three parts. A Sturm bound first turns the finite Hecke
equations into conditions at all good primes. We then identify the
field of definition of the inert-prime kernel as a subfield of the
ordinary ray class field of modulus four. Finally, descent at two
gives semisimplicity and the multiplicity of each nontrivial character
pair. These steps are carried out in Section~\ref{mod-sec:02-kernel}.

\subsection{Comparison on the common family}

\begin{corollary}\label{cor:comparison}
Suppose \(D=rs\equiv5\bmod 8\) with \(r,s\) distinct primes congruent
to \(7\bmod12\). Put \(d=\dim_{\mathbb Q}\mathbb T^\circ\). Then
\[
 h=1+\frac d2,\qquad n-a=d+e(d+2).
\]
The subspace indexed by ordinary nontrivial characters in the
mod-two construction has dimension \(d\). The dimension contributed
by exact order five equals the number of normalized weight-one
newforms in \(S\) with coefficient field \(\mathbb Q(\zeta_5)\).
\end{corollary}
\begin{proof}
Theorem~\ref{wt-thm:introduction-main} has \(c_D=2\), so
\(d=2(h-1)\). Substitute this in
Theorem~\ref{mod-thm:introduction-main}. There are \(|C[5]|-1\)
characters of exact order five by finite abelian group duality.
Both multiplicity formulas therefore give \(2(|C[5]|-1)\).
\end{proof}

These are equalities of dimensions. No identification between the
two Hecke modules is assumed. To keep track of the different
character groups, \(A\) denotes the ordinary class group for the
weight-one argument. In Section~\ref{mod-sec:02-kernel} the ordinary
group is \(C\) and \(A\) denotes a ray class group.

\section{Artin representations at level \texorpdfstring{\(3D\)}{3D}}\label{wt-sec:02-forms}
We retain the notation of Section~\ref{wt-sec:wtstatement}. The choice of a prime over
\(3\) distinguishes the two conjugate characters that induce a newform
from \(K\) and allows us to determine its coefficient field. For every
other newform in \(S\), a nonreal coefficient field must ramify at \(2\).
For a number field \(F\subset\overline{\mathbb Q}\), write
\(G_F=\operatorname{Gal}(\overline{\mathbb Q}/F)\). We use Artin
reciprocity with arithmetic Frobenius, so the value of a finite-order
Hecke character at an unramified prime ideal is its value on arithmetic
Frobenius.

\begin{theorem}[Weight-one Artin correspondence]\label{wt-thm:artin}
Normalized newforms in \(S\) correspond to odd irreducible complex
two-dimensional Artin representations of conductor \(N\) and determinant
\(\chi_{-3D}\). At every prime the local Euler factor is determined
by Frobenius on the inertia invariants. The finite conductor of the
induction of a finite-order character of a quadratic field \(E\) is
\(\lvert\mathrm{disc}(E)\rvert\) times the norm of its finite conductor.
\end{theorem}

Deligne and Serre attach the representation to the form and identify
its conductor and local factors \cite[Th\'eor\`emes~4.1 and~4.6]{ds}.
Buzzard records Khare and Wintenberger's converse (Corollary~10.2)
in the introduction and the induction conductor formula in the count
of dihedral forms \cite[pp.~2 and~6]{buz}.
The coprime fundamental discriminants \(D\) and \(-3\) give
\(\chi_{-3D}=\chi_D\chi_{-3}\), of conductor \(3D\) and parity \(-1\).
The level of any newform contributing to \(S\) divides \(N\) and is
divisible by this character conductor. Hence \(S\) is spanned by
newforms of level \(N\).

For a quadratic field \(E\) of discriminant \(d\), write \(\chi_d\) for
its quadratic character. We call a form \(E\)-induced if its
representation is \(\rho=\operatorname{Ind}_{G_E}^{G_{\mathbb Q}}\phi\)
for a character \(\phi\). At a good prime \(\ell\) split in \(E\),
the eigenvalues of Frobenius are the values of \(\phi\) at the two
primes over \(\ell\). At an inert good prime Frobenius interchanges the
two lines and its square acts on either line by \(\phi((\ell))\).
Taking determinants and extending multiplicatively gives
\begin{equation}\label{wt-eq:forms-determinant}
  (\det\rho)(n)=\chi_d(n)\,\phi((n))
  \qquad(n>0,\ \gcd(n,\operatorname{cond}\rho)=1).
\end{equation}
If \(E\) is real, write the two real components of \(\phi\) as
\(\operatorname{sgn}^{k_1}\) and \(\operatorname{sgn}^{k_2}\), with
\(k_1,k_2\in\{0,1\}\). Complex conjugation has eigenvalues
\((-1)^{k_1}\) and \((-1)^{k_2}\), so oddness requires exactly one
sign component. If \(E\) is imaginary, complex conjugation interchanges
the lines and squares to the identity, so its determinant is \(-1\).

\begin{lemma}\label{wt-lem:forms-units}
Let \(d\) be a prime congruent to \(1\bmod 4\), or a product \(p_1p_2\)
of distinct primes congruent to \(3\bmod 4\). Let \(F=\mathbb Q(\sqrt d)\)
and let \(\varepsilon>1\) be its fundamental unit in the embedding
\(\sqrt d>0\). Then the following hold.
\begin{enumerate}[label=(\roman*)]
\item If \(d\) is prime, then \(\operatorname{N}_{F/\mathbb Q}\varepsilon=-1\).
\item If \(d=p_1p_2\), then \(\varepsilon\) is totally positive and
belongs to \(p_1 F^{\times 2}=p_2 F^{\times 2}\).
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose that \(\varepsilon\) has norm \(1\). Its trace
\(T=\varepsilon+\varepsilon^{-1}>2\) satisfies \(T^2-4=dy^2\), where
\(\varepsilon=(T+y\sqrt d)/2\) and \(T\equiv y\pmod 2\).
The squarefree parts of \(T-2\) and \(T+2\) are coprime and have
product \(d\). Indeed, for odd \(T\) the factors themselves are
coprime. For even \(T\), put \(T=2u\) and \(y=2v\). Reduction of
\(u^2-dv^2=1\) modulo \(4\) gives \(v\) even and \(u\) odd. Now
\((u-1)/2\) and \((u+1)/2\) are consecutive positive integers with
product \(d(v/2)^2\), and \(T\pm2=4((u\pm1)/2)\).

Neither squarefree part can be \(1\). The identities
\[
  (\varepsilon+1)^2=(T+2)\varepsilon,\qquad
  (\varepsilon-1)^2=(T-2)\varepsilon
\]
would then make \(\varepsilon\) a square in \(F\). A square root
would have valuation zero at every finite prime and so would be a
unit, contrary to the choice of a generator modulo \(\{\pm1\}\).
For prime \(d\) this rules out norm \(1\). For \(d=p_1p_2\), a unit
of norm \(-1\) would give \(x^2-dz^2=-4\) and hence
\(x^2\equiv-4\pmod{p_1}\), impossible for \(p_1\equiv3\pmod4\).
Thus \(\varepsilon\) and its conjugate \(\varepsilon^{-1}\) are
positive. The two squarefree parts are \(p_1,p_2\). For each
\(T\pm2=p_i t^2\), the corresponding identity gives
\(\varepsilon=p_i((\varepsilon\pm1)/(p_i t))^2\).
\end{proof}

Since \(D\equiv1\pmod3\), the prime \(3\) splits in \(K\). At either
prime \(\lambda\) over \(3\) we identify
\((\mathcal O_K/\lambda)^\times=\mathbb F_3^\times\) with \(\{\pm1\}\).

\begin{definition}\label{wt-def:forms-compatible}
For a prime \(\lambda\mid3\) of \(K\), a real place \(\tau\) of \(K\)
is \emph{compatible} with \(\lambda\) if
\[
    u\bmod\lambda=\operatorname{sgn}(\tau(u))
    \qquad\text{for every }u\in\mathcal O_K^\times.
\]
\end{definition}

\begin{proposition}\label{wt-prop:ray}
Fix one of the two primes \(\lambda\) over \(3\) in \(K\). There are
\(c_D\) compatible choices of a real place \(\tau\) such that a
finite-order Hecke character of conductor \(\lambda\tau\) induces
a newform in \(S\). For each choice the characters are exactly
\(\xi_\tau\psi\), where \(\xi_\tau\) is quadratic and \(\psi\) ranges
over the characters of \(A\). These characters give the \(K\)-induced
newforms once each. If \(\psi\) has order \(m\), the newform has
coefficient field \(\mathbb Q(\zeta_m)\).
\end{proposition}

\begin{proof}
The conductor fixes the possible local characters. We count their
extensions by the ray class sequence and recover the coefficient
field from the Galois action on these extensions.

\emph{The finite prime and the real sign.}
By Theorem~\ref{wt-thm:artin}, an inducing character \(\phi\) over \(K\)
must have finite conductor of norm \(N/D=3\), hence conductor
\(\lambda\) or its conjugate \(\bar\lambda\) at the finite places.
Conjugating \(\phi\) interchanges these primes and gives an isomorphic
induction. Fix the representative with finite conductor \(\lambda\).
Its residue character is the unique nontrivial character of
\(\mathbb F_3^\times\), and oddness singles out one real sign at a
place \(\tau\). The resulting character of the local data sends
\((a,e)\) to \(ae\). In the exact sequence
\[
 \mathcal O_K^\times \longrightarrow
 \mathbb F_3^\times\times\{\pm1\} \longrightarrow
 \mathrm{Cl}_{\lambda\tau}(K) \longrightarrow A \longrightarrow 1
\]
the first map records residue and sign. The second takes \((a,e)\)
to the ray class of \((x)\) for any \(x\) of that residue and sign.
Two choices of \(x\) have quotient congruent to \(1\) at \(\lambda\)
and positive at \(\tau\), as required by the ray condition.
Thus \((a,e)\mapsto ae\) descends to the kernel of the map to \(A\)
precisely when \(\tau\) is compatible with \(\lambda\).
The unit \(-1\) satisfies the condition at both places. For \(D=q\),
Lemma~\ref{wt-lem:forms-units} gives opposite signs for the fundamental
unit, exactly one of which equals its residue. For \(D=rs\) both
signs are positive. The same lemma writes the fundamental unit as
\(\varepsilon=r\gamma^2\), with \(\gamma\) a unit at \(\lambda\). Since
\(r\equiv1\pmod3\) and every element of \(\mathbb F_3^\times\)
squares to \(1\), we have \(\varepsilon\bmod\lambda=1\). Both places
are compatible.

\emph{The quadratic character and its ordinary twists.}
For each compatible \(\tau\), the local character extends to the
finite abelian ray class group. Indeed, a character on a subgroup
extends across each new generator by taking a root of its prescribed
power in \(\mathbb C^\times\). All extensions differ by characters
of \(A\), and each has exact conductor \(\lambda\tau\), since both
local components are nontrivial.

The ordinary class number \(h\) is odd. Otherwise a quadratic character
of \(A\) would give a totally real quadratic extension \(L/K\)
unramified at every finite prime. Conjugation in \(K/\mathbb Q\)
inverts ideal classes, since \(\mathfrak a\bar{\mathfrak a}\) is
principal. It therefore fixes the quadratic character, so \(L/\mathbb Q\)
is Galois of degree four. At any prime dividing \(D\) the inertia
group has order two and maps onto \(\operatorname{Gal}(K/\mathbb Q)\).
A cyclic group of order four has its unique subgroup of order two in
the kernel of this quotient. Thus \(L\) is biquadratic. Its three real
quadratic subfields would have odd positive fundamental discriminants
dividing \(D\). The only such nontrivial discriminant is \(D\) itself,
since in the product case \(r,s\equiv3\pmod4\).

For one extension \(\phi_0\), its square descends to a character of
\(A\). Squaring permutes the characters of this odd-order group.
Dividing \(\phi_0\) by the unique ordinary square root of \(\phi_0^2\)
gives the unique quadratic ray character \(\xi_\tau\) extending the
local character. Hence the \(h\) extensions are the characters
\(\phi=\xi_\tau\psi\) of the statement.

\emph{Induction and the coefficient field.}
For each positive integer \(n\) prime to \(N\), the real sign of \(n\)
is positive and \(\phi((n))=\chi_{-3}(n)\) by its residue at
\(\lambda\). Formula~\eqref{wt-eq:forms-determinant} gives the primitive
determinant \(\chi_D\chi_{-3}=\chi_{-3D}\). The real sign gives oddness,
and Theorem~\ref{wt-thm:artin} gives conductor \(D\operatorname{N}\lambda=N\).
On restriction to \(G_K\) the induction is the sum of \(\phi\) and its
conjugate. Their distinct finite conductors make the two character
lines distinct, and the other coset interchanges them. This proves
irreducibility. It also recovers \(\phi\) as the unique constituent
with conductor \(\lambda\) at the finite places. Thus induction gives
all \(K\)-induced newforms exactly once with \(\lambda\) fixed.

Let \(m\) be the order of \(\psi\) and put \(F=\mathbb Q(\zeta_m)\).
In the basis indexed by the two cosets of \(G_K\) in \(G_{\mathbb Q}\),
each nonzero matrix entry of the induction \(\rho_\phi\) is a value
of \(\phi=\xi_\tau\psi\), hence lies in \(F\). At any prime \(\ell\),
the inertia invariants are cut out over \(F\) by the equations
\(\rho_\phi(u)v=v\) for \(u\) in the inertia group \(I_\ell\).
A Frobenius lift normalizes \(I_\ell\), so it acts on this subspace
over \(F\). By Theorem~\ref{wt-thm:artin} the local Euler polynomial of
the corresponding newform \(f_\phi\) therefore lies in \(F[X]\),
including at \(\ell\mid N\). Expanding the reciprocal Euler factors
gives \(E_{f_\phi}\subseteq F\).

For \(\nu\in\operatorname{Gal}(F/\mathbb Q)\), applying \(\nu\)
entrywise to the induction matrices gives the induction of
\(\nu\circ\phi=\xi_\tau(\nu\circ\psi)\), since \(\xi_\tau\) takes
values in \(\{\pm1\}\). This carries the equations for the inertia
invariants and the Frobenius action to those for \(\nu\circ\phi\).
Consequently the Euler factors give
\(\nu(a_n(f_\phi))=a_n(f_{\nu\circ\phi})\) for every \(n\ge1\).
If \(\nu\) fixes \(E_{f_\phi}\) pointwise, the two newforms coincide.
Since \(\nu\circ\phi\) still has finite conductor \(\lambda\), uniqueness
of the constituent with that conductor gives \(\nu\circ\phi=\phi\).
Thus \(\nu\) fixes every value of \(\psi\), including a primitive
\(m\)-th root of unity. The subgroup fixing \(E_{f_\phi}\) is trivial,
so \(E_{f_\phi}=F\), also for \(m=1\).
\end{proof}

For nontrivial \(\psi\), its order \(m\) is odd and greater than one,
so \(\zeta_m\) is nonreal. The roots of \(X^m-1\) in its splitting
field over \(\mathbb F_2\) are simple. They lift to the corresponding
unramified extension of \(\mathbb Q_2\), so \(\mathbb Q(\zeta_m)\)
is unramified at \(2\). For the exceptional projective images
\(A_4,S_4,A_5\), the restriction on the coefficient field comes from
the order of the eigenvalue ratio.

\begin{lemma}\label{wt-lem:forms-projective-orders}
Let \(G\subset\mathrm{GL}_2(\mathbb C)\) be finite and irreducible.
If \(G\) preserves no unordered pair of distinct complex lines, then
every element of its projective image has order at most five.
\end{lemma}

\begin{proof}
Write \(H\) for the projective image acting on \(\mathbb P^1(\mathbb C)\).
Every nonidentity element fixes exactly its two eigenlines. Let
\(e_1,\ldots,e_k\) be the stabilizer orders of representatives of the
orbits of points with nontrivial stabilizer. Counting pairs of a
nonidentity element and a point it fixes gives
\[
   \sum_{j=1}^k (1-1/e_j)=2-2/|H|.
\]
Indeed an orbit contributes \((|H|/e_j)(e_j-1)\) pairs.
Irreducibility gives \(|H|>1\). Since \(2\le e_j\le|H|\), the sum
has two or three terms. Two terms would force both \(e_j=|H|\),
giving two fixed lines. With three terms in increasing order we have
\(\sum_j1/e_j>1\), so \(e_1=2\). If \(e_2=2\), then
\(|H|/e_3=2\), giving an invariant pair. Thus \(e_2=3\) and
\(e_3\le5\). Each nonidentity element belongs to a point stabilizer,
which proves the bound.
\end{proof}

\begin{proposition}\label{wt-prop:selection}
Every newform in \(S\) whose coefficient field is nonreal and unramified
at \(2\) is induced from \(K\).
\end{proposition}

\begin{proof}
We first place the Fourier coefficients in the field generated by the
traces of the Artin representation. For quadratic inductions we examine
each discriminant allowed by the conductor. For the exceptional images
we bound the trace field and determine the action of inertia at \(2\).

\emph{Traces control every Fourier coefficient.}
Let \(\rho\) on \(V=\mathbb C^2\) correspond to \(f\) by
Theorem~\ref{wt-thm:artin}. If a subfield of \(\mathbb C\) contains all
traces of \(\rho\), it contains \(E_f\). At a good prime the two
nonconstant coefficients of the Euler polynomial are the negative
Frobenius trace and the rational determinant. At \(\ell\mid N\) the
ramified determinant gives positive codimension for the inertia
invariants, and the Artin conductor exponent one bounds that
codimension by one. Let \(J\)
be the finite image of inertia and let \(F_\ell\) be the image of
a Frobenius lift. Averaging over \(J\) projects onto the invariant
line, so the trace on that line is
\[
    \operatorname{tr}(F_\ell\mid V^J)
       =\frac{1}{|J|}\sum_{u\in J}\operatorname{tr}(F_\ell u).
\]
This gives the linear Euler polynomial at \(\ell\). Expanding the
Euler factors now puts every \(a_n(f)\) in the same field.

\emph{The possible inducing fields.}
If the image preserves an unordered pair of distinct lines, it acts
transitively on the pair by irreducibility. The stabilizer of one
line in \(G_{\mathbb Q}\) is \(G_E\) for a quadratic field \(E\), and
the character \(\phi\) on that line induces \(\rho\). This applies to
each possible pair. Put \(d=\mathrm{disc}(E)\) and let \(\mathfrak f\)
be the finite conductor of \(\phi\). Theorem~\ref{wt-thm:artin} gives
\(|d|\operatorname{N}\mathfrak f=3D\).
The odd fundamental discriminants with \(|d|\mid3D\) are the
nontrivial signed divisors congruent to \(1\bmod4\). Besides \(D\),
they are \(-3,-3D\) in the prime case. For \(D=rs\) the four further
candidates are \(-r,-s,3r,3s\).

For \(d=-3D\) the finite conductor is one. Since \(E\) is imaginary,
\(\phi\) is an ordinary ideal class character. Conjugation inverts
classes, so on \(G_E\) the traces are \(z+z^{-1}\) for roots of
unity \(z\). On the other coset the traces vanish. Thus \(E_f\) lies
in a real cyclotomic subfield.

For \(d=-3\) the conductor has norm \(D\). Each prime \(p\mid D\)
splits, so exactly one prime over each \(p\) occurs, with exponent
one. The ring \(\mathbb Z[\zeta_3]\) is norm-Euclidean. Rounding the
two coordinates of a quotient leaves \(x+y\zeta_3\) with
\(|x|,|y|\le1/2\), of norm \(x^2-xy+y^2\le3/4\). Thus the ray class
group is a quotient of
\((\mathcal O_E/\mathfrak f)^\times=\prod_{p\mid D}\mathbb F_p^\times\).
By the Chinese remainder theorem every tuple is represented by a
positive integer \(n\) prime to \(3D\). The principal ideals \((n)\)
therefore generate the ray class group, and
\eqref{wt-eq:forms-determinant} gives \(\phi((n))=\chi_D(n)\).
All values of \(\phi\) are signs, so the traces are rational and
\(E_f=\mathbb Q\).

\emph{The four additional discriminants are impossible.}
Suppose \(D=rs\) and let \((a,b)\) be either ordering of \(r,s\).
For \(d=-a\), the prime \(3\) is inert
because \((-a/3)=-1\). The required norm \(3b\) has odd valuation at
\(3\), whereas the norm of every ideal of \(E\) has even valuation there.
For \(d=3a\), the conductor must have norm \(b\). This forces \(b\)
to split and \(\mathfrak f\) to be a single prime \(\mathfrak b\)
over \(b\). If \(\tau_E\) is the real place carrying the sign, the
finite character \(\eta\) of
\((\mathcal O_E/\mathfrak b)^\times=\mathbb F_b^\times\) satisfies
\(\phi((x))=\eta(x\bmod\mathfrak b)\operatorname{sgn}(\tau_E(x))\)
for \(x\in E^\times\) a unit at \(\mathfrak b\). For \(n>0\) coprime
to \(3D\),
\[
   \eta(n\bmod b)=\phi((n))=\frac{\chi_{-3D}(n)}{\chi_{3a}(n)}
                  =\chi_{-b}(n)=\left(\frac{n}{b}\right)
\]
by \eqref{wt-eq:forms-determinant}. Such \(n\) represent every nonzero
residue modulo \(b\). By Lemma~\ref{wt-lem:forms-units} the fundamental
unit of \(E\) is totally positive and has the form
\(\varepsilon=3\gamma^2\). Here \(\gamma\) is a unit at \(\mathfrak b\),
so \(\eta(\varepsilon\bmod\mathfrak b)=(3/b)=-1\) by quadratic
reciprocity and \(b\equiv7\pmod{12}\). The real sign of \(\varepsilon\)
is \(+1\). This gives \(\phi((\varepsilon))=-1\) on the unit ideal.

\emph{The exceptional projective images.}
If the image preserves no pair of lines, Lemma~\ref{wt-lem:forms-projective-orders}
bounds the order of each projective element by five. For a matrix in
the image let \(v\) be its eigenvalue ratio and \(\delta\in\{\pm1\}\)
its determinant. Its trace is \(\pm\sqrt{\delta}(w+w^{-1})\) with
\(w^2=v\). For \(v\) of orders \(1,2,3,4\) the respective possibilities
for \(w+w^{-1}\) are \(\pm2,0,\pm1,\pm\sqrt2\). For order \(5\),
one of \(w,-w\) is a primitive fifth root of unity, and
\(\zeta_5+\zeta_5^{-1}\) satisfies \(X^2+X-1=0\).
Since \(i=\zeta_8^2\) and \(\sqrt2=\zeta_8+\zeta_8^{-1}\), all
traces, and thus \(E_f\), lie in
\(M=\mathbb Q(\zeta_8,\sqrt5)\).

The field \(\mathbb Q_2(\sqrt5)\) is unramified quadratic, since
\((1+\sqrt5)/2\) satisfies \(X^2-X-1\), irreducible modulo \(2\).
The polynomial \((X+1)^4+1\) of \(\zeta_8-1\) is Eisenstein at \(2\)
and remains so over this unramified extension. The local degree is
eight and the ramification index is four. Thus inertia at \(2\)
in \(M/\mathbb Q\) has order four, and its fixed field is \(\mathbb Q(\sqrt5)\).
Every subfield of \(M\) unramified at \(2\) is therefore real.
The inducing fields of discriminants \(-3\) and \(-3D\) give real
coefficients, and the four additional discriminants for \(D=rs\)
give no forms. This leaves the \(K\)-induced forms of
Proposition~\ref{wt-prop:ray}.
\end{proof}

\section{The class group and the Hecke algebra}\label{wt-sec:03-recovery}

We retain the notation of Section~\ref{wt-sec:wtstatement} and write
\(\widehat A=\mathrm{Hom}(A,\mathbb C^\times)\) for the character group
of \(A\). Its characters have odd order. We use this both to identify
their cyclotomic fields and to compute the eigenvalues at \(3\).

\begin{lemma}\label{wt-lem:recovery-odd-class-number}
Suppose that \(D=q\) is prime with \(q>5\) and \(q\equiv1\pmod {12}\),
or that \(D=rs\) for distinct primes \(r,s\equiv7\pmod {12}\).
Then the ordinary class number of \(\mathbb Q(\sqrt D)\) is odd.
\end{lemma}

\begin{proof}
If \(h\) were even, a quadratic character of \(A\), viewed as a Galois
character as in Proposition~\ref{wt-prop:ray}, would cut out a totally real
quadratic extension \(L/K\) unramified at every finite prime.
Conjugation in \(K\) inverts ideal classes, since
\(\mathfrak a\overline{\mathfrak a}=(\mathrm N\mathfrak a)\). It therefore
fixes the quadratic character, so \(L/\mathbb Q\) is Galois. At a prime
dividing \(D\), inertia in \(L/\mathbb Q\) has order two and maps onto
\(\mathrm{Gal}(K/\mathbb Q)\). This rules out a cyclic group of order
four, whose unique involution would lie in \(\mathrm{Gal}(L/K)\).
Thus \(L\) has three real quadratic subfields, each of odd fundamental
discriminant dividing \(D\). The only divisor greater than one of \(D\)
congruent to \(1\) modulo \(4\) is \(D\) itself in both cases. This
contradicts the existence of the other two subfields.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{wt-thm:introduction-main}]
We pass from complex eigensystems to rational fields by taking Galois
orbits. The orbits of class characters give the factors of
\(\mathbb T^\circ\), and their multiplicities give the primary cyclic
factors of \(A\).

\emph{One field for each orbit of newforms.}
The character \(\chi_{-3D}\) has conductor \(N\), so no form of lower
level can contribute an oldform. The normalized newforms thus form a
basis of \(S\). Write \(a_n(f)\) for the \(n\)-th Fourier coefficient
of such a form \(f\). By Theorem~\ref{wt-thm:artin}, the good eigenvalues
\(a_\ell(f)\) are the Frobenius traces of its Artin representation
\(\rho_f\). These traces and the fixed determinant characterize
\(\rho_f\) up to isomorphism \cite[Th\'eor\`eme~4.1]{ds}. Consequently
two normalized newforms with the same good eigenvalues coincide.

The representations have finite image, so their Frobenius eigenvalues,
including those on inertia invariants, lie in a common cyclotomic field
\(M\). We enlarge \(M\) to contain the values of all characters of \(A\).
The local Euler factors give \(a_n(f)\in M\) for every \(n\). Conjugating
\(\rho_f\) conjugates each local Euler factor and preserves the conductor,
parity and rational determinant. Hence \(\mathrm{Gal}(M/\mathbb Q)\)
acts on the normalized newforms by conjugating their coefficients.
An automorphism fixing the good eigenvalues of \(f\) fixes \(f\), so
these eigenvalues generate \(E_f\).

Evaluation at \(f\) therefore maps \(\mathbb T\) onto \(E_f\), since a
rational subalgebra of a number field is a field. Two evaluation maps
with the same kernel give a rational isomorphism of their images matching
all good eigenvalues. This isomorphism extends to an automorphism of
\(M\), so the forms are conjugate. Conversely, conjugate forms have the
same kernel. The intersection of the kernels is zero by the newform
basis. The Chinese remainder theorem for these distinct maximal ideals
now gives one factor \(E_f\) of \(\mathbb T\) per Galois orbit.

\emph{The factors from class characters.}
Fix a prime \(\lambda\) of \(K\) above \(3\). By
Proposition~\ref{wt-prop:ray}, each compatible real place \(\tau\) gives
one copy of \(\widehat A\) among the newforms, with \(\psi\) indexing
the induction of \(\xi_\tau\psi\).
This indexing respects Galois conjugation, since \(\xi_\tau\) takes
rational values and conjugating an induced representation conjugates
its inducing character. For \(\psi\) of order \(m\) the coefficient
field is \(\mathbb Q(\zeta_m)\). Lemma~\ref{wt-lem:recovery-odd-class-number}
gives \(m\) odd. The trivial character gives \(\mathbb Q\). For \(m>1\)
the field is nonreal and unramified at \(2\). Indeed, for \(d\) with
\(m\mid 2^d-1\), the \(m\)-th roots in \(\mathbb F_{2^d}\) lift as
simple roots of \(X^m-1\) to the unramified extension of \(\mathbb Q_2\)
of degree \(d\). Proposition~\ref{wt-prop:selection} accounts for every
newform with the two required field properties.

Evaluation at the characters of \(A\) likewise gives one factor of
\(\mathbb Q[A]\) for each Galois orbit in \(\widehat A\). Indeed, its
image at \(\psi\) is the field generated by \(\psi(A)\), and character
orthogonality makes the joint evaluation injective. The same
maximal-ideal argument applies. The element \(\sum_{a\in A}a\)
evaluates to \(h\) at the trivial character and to zero at every other
character. Quotienting by its rational span removes precisely the
trivial factor. The \(c_D\) choices of \(\tau\) give the asserted
algebra and its dimension \(c_D(h-1)\), including the zero algebra
when \(h=1\).

\emph{Recovery from cyclotomic multiplicities.}
The largest odd order of a root of unity in \(\mathbb Q(\zeta_m)\) is
\(m\) for \(m\) odd. In fact, adjoining a primitive root of odd order
\(b\) gives \(\mathbb Q(\zeta_{\mathrm{lcm}(m,b)})\). Every proper odd
multiple of \(m\) has strictly larger Euler totient, so containment
forces \(b\mid m\). Thus the rational isomorphism class of the field
determines \(m\). In particular the forms with field \(\mathbb Q(\zeta_m)\)
for \(m>1\) come from exactly the characters of order \(m\) for each
of the \(c_D\) real-place choices.

For odd \(m>1\), let \(b_m\) be the multiplicity of this field in
\(\mathbb T^\circ\) and \(n_m\) the number of characters of \(A\) of
exact order \(m\). Each such character has \(\varphi(m)\) Galois
conjugates, since its values generate \(\mathbb Q(\zeta_m)\). Thus
\[
 n_m=\frac{\varphi(m)b_m}{c_D}.
\]
If the multiset is empty, the dimension formula gives \(h=1\).
Otherwise some \(b_p>0\) for an odd prime \(p\), since a power of a
nontrivial character has prime order. The characters killed by \(p\)
form a vector space over \(\mathbb F_p\) of some dimension \(u>0\).
Then \(b_p=c_D(p^u-1)/(p-1)\equiv c_D\pmod p\), so the multiset
itself distinguishes the two possible values of \(c_D\).

For an odd prime \(p\) and \(j\ge1\) the number of characters killed
by \(p^j\) is
\[
 B_{p,j}=1+\sum_{i=1}^j n_{p^i},\qquad B_{p,0}=1.
\]
A cyclic factor of order \(p^k\) contributes \(p^{\min(j,k)}\) to
\(B_{p,j}\). Hence \(\log_p(B_{p,j}/B_{p,j-1})\) counts the cyclic
\(p\)-primary factors of order at least \(p^j\). Successive differences
give the number of factors of each order. This determines \(\widehat A\)
and thus \(A\), since a finite abelian group and its character group
have the same cyclic factors.
\end{proof}

\begin{proposition}\label{wt-prop:badprime}
Suppose that \(D=q\) is prime and put \(g=\dim_{\mathbb C} S\).
Let \(t\) be the order in \(A\) of either prime ideal over \(3\). For
the usual operator \(U_3\) in the arithmetic Fourier normalization,
\[
 \det(Z-U_3^8\mid S)=(Z-1)^{g-h}(Z^t-1)^{h/t}.
\]
\end{proposition}

\begin{proof}
We read \(U_3\) on the inertia-invariant line. Evaluation at a prime
above \(3\) gives the eigenvalues on the \(K\)-induced forms. For the
remaining quadratic inductions and the exceptional projective images
we bound the order of the local eigenvalue.

\emph{The eigenvalue on the invariant line.}
In the arithmetic normalization \(U_3\) sends
\(\sum_{n\ge1}a_n e^{2\pi i n z}\) to
\(\sum_{n\ge1}a_{3n}e^{2\pi i n z}\), so its eigenvalue on a
normalized newform \(f\) is \(a_3(f)\). Let \(\rho_f\) act on \(V\),
let \(I_3\) denote inertia at \(3\), and let \(F\) lift arithmetic
Frobenius at \(3\). The conductor exponent is one. In the Artin
conductor formula
\[
 1=\dim V-\dim V^{I_3}+\mathrm{Swan}_3(\rho_f)
\]
the ramified determinant forces positive codimension. Thus the Swan
term vanishes and the invariant space is a line. Since the image is
finite, the restriction to inertia splits as
\(1\oplus\chi_{-3q}|_{I_3}\), so the inertia image
is generated by an involution with eigenvalues \(1,-1\). Frobenius
normalizes this order-two group and therefore commutes with its
generator. Write \(x,y\) for the eigenvalues of \(\rho_f(F)\) on the
invariant line and the other inertia eigenspace, respectively.
By Theorem~\ref{wt-thm:artin} the local Euler factor is
\((1-xX)^{-1}\), so its linear coefficient is \(a_3(f)=x\)
\cite[Introduction and \S2]{buz}. The scalar \(x\) is independent of
the lift of Frobenius.

\emph{The \(h\) inductions from \(K\).}
Fix a prime \(\lambda\mid3\) in \(K\). Proposition~\ref{wt-prop:ray}
gives one compatible real place \(\tau\) and all \(h\) forms with
inducing characters \(\xi_\tau\psi\), \(\psi\in\widehat A\). At the
split prime \((3)=\lambda\bar\lambda\), the local representation is
the direct sum of the characters at \(\lambda\) and \(\bar\lambda\).
Only the latter is unramified. With prime ideals corresponding to
arithmetic Frobenius,
\[
 x=\xi_\tau(\bar\lambda)\psi([\bar\lambda]),\qquad
 x^8=\psi([\bar\lambda])^8.
\]
Here \(\xi_\tau(\bar\lambda)=\pm1\). The classes of \(\lambda\)
and \(\bar\lambda\) are inverse and have order \(t\). Restriction to
\(\langle[\bar\lambda]\rangle\) is onto on character groups, since
a character on a subgroup of a finite abelian group extends by
extracting roots as one adjoins generators. Thus \(\psi([\bar\lambda])\)
runs through all \(t\)-th roots, each \(h/t\) times. The integer
\(t\) is odd by Lemma~\ref{wt-lem:recovery-odd-class-number}, so raising
to the eighth power permutes these roots.

\emph{The other quadratic inductions.}
Suppose a form outside this family has projective image preserving
an unordered pair of lines. Irreducibility makes the action on the
pair transitive. The subgroup of \(G_{\mathbb Q}\) fixing one of the
lines has index two, so it is \(G_E\) for a quadratic field \(E\).
The two lines realize \(\rho_f\) as the induction of the character
of \(G_E\) on the first line. By Theorem~\ref{wt-thm:artin} the
absolute discriminant of \(E\) divides \(3q\). The possible quadratic
discriminants are \(q,-3,-3q\), and the first belongs to the family
already counted. For either remaining discriminant \(\delta\), the
prime \(3\) ramifies in \(E\), and the inducing character has finite
conductor of norm \(3q/|\delta|\), prime to \(3\).

Let \(\mathfrak p\) be the prime of \(E\) above \(3\). Its residue degree
is one, so the unramified character at \(\mathfrak p\) is the restriction
of the unramified character \(\eta\) of \(G_{\mathbb Q_3}\) with the same
Frobenius value. Local induction therefore gives
\(\eta\otimes(1\oplus\chi_{\delta,3})\), where \(\chi_{\delta,3}\)
is the local quadratic character of \(E_{\mathfrak p}/\mathbb Q_3\).
Since \(3\) splits in \(K\), the element \(q\) is a square in
\(\mathbb Q_3^\times\). Thus both discriminants give
\(\chi_{\delta,3}=\chi_{-3q}|_{G_{\mathbb Q_3}}\).
Comparing determinants gives \(\eta^2=1\). The invariant line
therefore has \(x=\eta(F)=\pm1\).

\emph{The exceptional projective images.}
It remains to consider a projective image \(H\) preserving no unordered
pair of lines. This includes the tetrahedral \(A_4\), octahedral
\(S_4\) and icosahedral \(A_5\) images. We bound the stabilizer in
\(H\) of the inertia-invariant line. Each nonidentity element of \(H\)
fixes two points of \(\mathbb P^1(\mathbb C)\), the eigenlines of a
nonscalar matrix of finite order. Let \(e_1\le\cdots\le e_k\) be the
stabilizer orders, one for each orbit of points with nontrivial
stabilizer. Counting pairs consisting of a nonidentity element and
one of its fixed points gives
\[
 \sum_{i=1}^k (1-1/e_i)=2-2/|H|.
\]
Each term is at least \(1/2\) and less than one, so \(2\le k\le3\).
If \(k=2\), the equality forces \(e_1=e_2=|H|\), giving two fixed
points. Thus \(k=3\), and \(\sum_i 1/e_i>1\) forces \(e_1=2\) and
\(e_2\le3\). If \(e_2=2\), then \(e_3=|H|/2\) and its orbit is an
invariant pair. Hence the triples are \((2,3,3),(2,3,4),(2,3,5)\),
of group orders \(12,24,60\), respectively.

The stabilizer of the inertia-invariant line contains the projective
involution from \(I_3\), so its order is two or four. Only the triple
\((2,3,4)\) permits order four. The same stabilizer contains the image
of \(F\), whose projective order is the order of \(x/y\).
Consequently \((x/y)^4=1\). The quadratic determinant
gives \(xy=\pm1\), whence
\[
 x^8=(x/y)^4(xy)^4=1.
\]
On the newform basis the \(h\) inductions from \(K\) therefore
contribute \((Z^t-1)^{h/t}\). The other quadratic inductions and the
exceptional forms together contribute \((Z-1)^{g-h}\), as claimed.
\end{proof}

\section{The mod-two Hecke kernel at two-prime level}\label{mod-sec:02-kernel}

We retain the notation of Section~\ref{mod-sec:modstatement}. In particular, \(D=rs\equiv5\bmod8\),
where \(r,s\ge7\) are distinct primes congruent to \(3\bmod4\). We call a
prime \(p\) \emph{good} if \(p\nmid 2D\). We write \(k=\overline{\mathbb F}_2\)
and \(G_F\) for the absolute Galois group of a field \(F\). Frobenius elements
are arithmetic. We first extend the finite Hecke tests to all good primes and
identify \(V\) with the real identity-component two-torsion defined
over a quadratic extension of the ray class field of modulus two.
We then use descent through that extension to obtain simultaneous
Hecke eigenvectors on the nontrivial character spaces and compute
their multiplicities.

\subsection{The finite Hecke equations}

\begin{theorem}[Congruences, ray groups and reduction]\label{mod-thm:kernel-input-geometry}
For an integral weight-two form on \(\Gamma_0(M)\), vanishing of the
coefficients modulo a prime through
\([\mathrm{SL}_2(\mathbb Z):\Gamma_0(M)]/6\), including the constant
coefficient, implies vanishing at every index \cite[Theorem~9]{Purkait14}.
For a finite integral modulus \(\mathfrak m\) without real places the
ordinary ray group fits into the exact sequence
\[
 \mathcal O_K^\times\longrightarrow(\mathcal O_K/\mathfrak m)^\times
 \longrightarrow\mathrm{Cl}_{\mathfrak m}(K)\longrightarrow C\longrightarrow1
\]
and reciprocity identifies it with the Galois group of the ray class
field \cite[\S3.2.2]{KM}. For \(p\nmid 2D\), Eichler--Shimura gives
\(T_p=F_p+pF_p^{-1}\) on \(J[2]\), with arithmetic Frobenius \(F_p\)
\cite[proof of Proposition~4.1]{Wiese07}. For \(p\nmid 2D\), the same
relation holds on the subgroup of \(J_1(D)[2]\) fixed by all diamond
operators. The Jacobian \(J_0(D)\) has good
reduction away from \(D\) and semistable reduction at \(r,s\)
\cite[Chapters V--VI]{DR}. On its two-torsion inertia at these odd
semistable primes is tame cyclic with \((\eta-1)^2=0\) for a generator.
For a finite flat group scheme over \(\mathbb Z_2\) killed by two, upper
ramification groups in Serre's numbering act trivially for \(u>1\)
\cite[Lemma~3.3.2 and \S3.3.4]{BK14}. Every component of
\(X_0(D)(\mathbb R)\) contains a cusp \cite[Proposition~6.5.1]{Snowden}.
\end{theorem}

Let \(\mathbb T\) be the full integral Hecke algebra on
\(S_2(\Gamma_0(D))\), and let \(\mathbb B\) be its subalgebra generated over
\(\mathbb Z\) by the good \(T_p\). We write \(T_j\) for the Hecke operator
of index \(j\), with \(U_p=T_p\) for \(p\mid D\), and \(a_j(f)\) for the
coefficient of \(q^j\). We use the pairing
\begin{equation}\label{mod-eq:kernel-hecke-dual}
 S_2(\Gamma_0(D),\mathbb Z)
   \simeq \operatorname{Hom}_{\mathbb Z}(\mathbb T,\mathbb Z),
 \qquad f\longmapsto \bigl(T\longmapsto a_1(Tf)\bigr),
\end{equation}
where the lattice on the left consists of forms with integral Fourier
coefficients. Indeed, \(a_1(T_j f)=a_j(f)\), and the \(T_j\) span
\(\mathbb T\) additively by the Hecke multiplication formula. Over
\(\mathbb Q\) the pairing separates forms by their coefficients. It separates
operators too, since \(a_1(Tf)=0\) for all \(f\) implies
\(a_j(Tf)=a_1(TT_j f)=0\) for all \(j,f\). The two rational spaces are
therefore dual, and integrality on all \(T_j\) gives the stated lattice.

\begin{lemma}\label{mod-lem:kernel-finite-test}
Let \(D=rs\equiv5\bmod8\), where \(r,s\ge7\) are distinct primes
congruent to \(3\bmod4\), and let \(v\in U\).
Then \(v\in V\) is equivalent to \(T_pv=0\) at every
good prime inert in \(K\). Membership in \(V_0\) is equivalent to \(T_pv=0\)
at every good prime.
\end{lemma}

\begin{proof}
We realize matrix coefficients on real periods as Fourier coefficients and
apply the Sturm bound to two selections of their indices.

\emph{Fourier coefficients on the period lattice.}
Let \(\Lambda\) be the kernel of the exponential map from
\(\operatorname{Lie}(J)(\mathbb R)\) onto \(J(\mathbb R)^0\).
The map \(w\mapsto\exp(w/2)\) identifies \(\Lambda/2\Lambda\) with \(U\)
equivariantly for Hecke correspondences. The complexification of \(\Lambda\)
is \(\operatorname{Lie}(J_{\mathbb C})\), dual to the space of holomorphic
differentials \(S_2(\Gamma_0(D))\). The good correspondences are
self-transpose, so the same good algebra acts on both sides of this duality.
Lift \(v\) to \(w\in\Lambda\) and take any
\(\ell\in\operatorname{Hom}_{\mathbb Z}(\Lambda,\mathbb Z)\).
The rational functional \(T\mapsto\ell(Tw)\) on \(\mathbb B\otimes\mathbb Q\)
extends linearly to \(\mathbb T\otimes\mathbb Q\). By
\eqref{mod-eq:kernel-hecke-dual} there is a weight-two cusp form \(f\) of
level \(D\) with \(a_j(f)=\ell(T_jw)\) for every \(j\) prime to \(2D\).
These coefficients are integers. This construction uses the full cusp
space, including its old subspace.

\emph{The level of the selected series.}
Put \(m=2D\) and let \(\chi_D\) be the quadratic character of \(K\).
Use for \(I(j)\) either the indicator of \((j,m)=1\), or the indicator of
\((j,m)=1\) and \(\chi_D(j)=-1\). For a holomorphic form \(b\) of weight
two and level \(\Gamma_0(D)\) with trivial character, the series
\(\sum_{j\ge0} I(j)a_j(b)q^j\) has level \(\Gamma_0(m^2)\).
Indeed, with \(\zeta=\exp(2\pi i/m)\) it equals
\[
 \sum_{t\bmod m} c_t b(\tau+t/m),\qquad
 c_t=m^{-1}\sum_{j\bmod m} I(j)\zeta^{-tj}.
\]
For \(\gamma=\left(\begin{smallmatrix}\alpha&\beta\\ \gamma_0&\delta
\end{smallmatrix}\right)\in\Gamma_0(m^2)\) put
\(t'\equiv t\delta\alpha^{-1}\bmod m\).
Writing \(u_t=\left(\begin{smallmatrix}1&t/m\\0&1\end{smallmatrix}\right)\),
we have \(u_t\gamma u_{t'}^{-1}\in\Gamma_0(D)\). Its lower left entry
is \(\gamma_0\), and its upper right entry is
\(\beta+(t\delta-\alpha t')/m-t\gamma_0t'/m^2\).
The permutation \(t\mapsto t'\) multiplies by the unit square \(\delta^2\)
modulo \(m\), so it preserves \(c_t\). The translates are holomorphic at
each cusp since rational translation takes cusps to cusps. Both selections
discard the constant term. For the selected series the bound in
Theorem~\ref{mod-thm:kernel-input-geometry} is
\[
 \frac{[\mathrm{SL}_2(\mathbb Z):\Gamma_0(m^2)]}{6}
 =\frac{m^2}{6}\prod_{p\mid m}(1+1/p)=D(r+1)(s+1).
\]
Thus an integral selected series with even coefficients through this
bound has even coefficients at every index.

\emph{The two tests.}
If \(v\in V\), every retained index in the inert selection through the
bound has an inert prime divisor \(p\) to an odd exponent \(j\).
The recurrence \(T_{p^j}=T_pT_{p^{j-1}}-pT_{p^{j-2}}\), with \(T_1=1\),
makes \(T_{p^j}\) divisible by \(T_p\) in \(\mathbb Z[T_p]\) for odd \(j\).
Multiplicativity at relatively prime indices gives even coefficients
through the bound. Sturm gives \(\ell(T_pw)\equiv0\bmod2\) for every good
inert \(p\). Varying \(\ell\) gives \(T_pv=0\).

If \(v\in V_0\), take \(j\) prime to \(2D\) through the bound. The same
recurrence gives \(T_jv=v\) for a square \(j\) and \(T_jv=0\) otherwise.
The weight-two Eisenstein series
\((rE_2(r\tau)-E_2(\tau))/24\) on \(\Gamma_0(r)\) has coefficient
\(\sigma_1(j)\) when \(r\nmid j\), by the Fourier expansion of \(E_2\).
For odd \(j\), pairing each divisor with its complementary divisor shows
that \(\sigma_1(j)\) is odd exactly for squares. Subtract \(\ell(w)\)
times this Eisenstein series from \(f\) and select all indices prime to
\(2D\). Sturm now gives even coefficients at all such indices.
At every good prime \(p\) the Eisenstein coefficient \(1+p\) is even,
so \(T_pv=0\). Restricting either set of equations to \(P\) gives the
converse.
\end{proof}

\subsection{The field of the inert kernel}

\begin{definition}\label{mod-def:kernel-ray-fields}
Let \(H\) be the ordinary ray class field of \(K\) of modulus
\(2\mathcal O_K\), with no infinite places. Put
\(A=\operatorname{Gal}(H/K)\), \(L=\mathbb Q(\sqrt r,\sqrt s)\), and
\(E=HL\), inside a fixed algebraic closure of \(\mathbb Q\) in \(\mathbb C\).
\end{definition}

\begin{lemma}\label{mod-lem:kernel-ray-group}
Let \(D=rs\equiv5\bmod8\), where \(r,s\ge7\) are distinct primes
congruent to \(3\bmod4\). Then the following hold.
\begin{enumerate}[label=(\roman*)]
\item The class number \(h\) is odd and \(|A|=(1+2e)h\).
\item The extension \(E/K\) is the ordinary ray class field of modulus
\(4\mathcal O_K\).
\item Restriction identifies \(\operatorname{Gal}(E/\mathbb Q)\) with
\(\operatorname{Gal}(H/\mathbb Q)\times
 \operatorname{Gal}(\mathbb Q(\sqrt r)/\mathbb Q)\).
In the first factor, every element outside \(A\) is an involution acting on
\(A\) by inversion.
\end{enumerate}
\end{lemma}

\begin{proof}
We determine the odd part from the ordinary class group and the units,
and the quadratic part by reducing the modulus from four to two.

\emph{The odd part.}
Quadratic conjugation acts on \(C\) by inversion, since the product of an
ideal and its conjugate is rational principal. If \(h\) were even, an
index-two subgroup of \(C\) would therefore give a totally real,
everywhere unramified quadratic extension of \(K\) Galois over
\(\mathbb Q\). Its group over \(\mathbb Q\) would have order four. Inertia
at \(r\) would have order two and map onto \(\operatorname{Gal}(K/\mathbb Q)\),
so the group would be biquadratic. Its quadratic subfields would all be
real and unramified away from \(r,s\), including at \(2\). Among the
possible positive squarefree radicands \(r,s,rs\), only \(rs\) has odd
discriminant. This excludes a second quadratic subfield.

Write \(C_j\) for the ordinary ray class group modulo \(j\mathcal O_K\).
Theorem~\ref{mod-thm:kernel-input-geometry} identifies \(C_2\) with \(A\)
by reciprocity and gives the exact sequence
\begin{equation}\label{mod-eq:kernel-ray-sequence}
 \mathcal O_K^\times\longrightarrow(\mathcal O_K/2\mathcal O_K)^\times
 \longrightarrow A\longrightarrow C\longrightarrow 1 .
\end{equation}
The prime \(2\) is inert, so the residue unit group is \(\mathbb F_4^\times\).
The units have image generated by \(\varepsilon\bmod2\), since \(-1\)
reduces to \(1\). The kernel of \(A\to C\) thus has order \(1+2e\).
Conjugation inverts \(A\) as well, since odd rational units at \(2\) are
\(1\bmod2\). The square of any lift of conjugation belongs to \(A\) and
is fixed by inversion. Its order divides two, so it is trivial.

\emph{The quadratic extension at two.}
Let \(\mathcal O\) be the ring of integers of the completion of \(K\) at
\(2\). The kernel of \(C_4\to C_2\) is a quotient of
\((1+2\mathcal O)/(1+4\mathcal O)\). This group has order four, and the
class of the global unit \(-1\) is nonidentity in it and maps to the
identity in \(C_4\). Hence the kernel has order at most two.
For any rational \(t\) that is a unit at two, one of \(t,-t\) is
\(1\bmod4\), so every such rational principal ideal is already trivial
in this ordinary ray group.
The quadratic extension \(L/K=K(\sqrt r)/K\) is totally real. At \(r,s\)
its inertia over \(\mathbb Q\) has order two and maps isomorphically to
inertia in \(K\). At \(2\) it is the unramified base change of the
quadratic extension from \(\mathbb Q(\sqrt r)\), whose discriminant
\(4r\) has dyadic exponent two. Hence \(L/K\) has conductor dividing
\(4\mathcal O_K\). Since \([H:K]\) is odd, \(HL\) accounts for the whole
ray field of modulus \(4\mathcal O_K\). The only quadratic subfield of
\(H/\mathbb Q\) is \(K\), since every homomorphism to a group of order
two kills \(A\). Thus \(H\) and \(\mathbb Q(\sqrt r)\) are linearly
disjoint, giving the asserted direct product.
\end{proof}

\begin{proposition}\label{mod-prop:kernel-inert-field}
Let \(D=rs\equiv5\bmod8\), where \(r,s\ge7\) are distinct primes
congruent to \(3\bmod4\). For the compositum of
Definition~\ref{mod-def:kernel-ray-fields} one has
\[
                       V=J(E)[2]\cap U .
\]
\end{proposition}

\begin{proof}
We use the inert equations to determine the Galois group of the orbit of a
vector, then bound the conductor over \(K\).

\emph{Involutions and reality.}
At a good prime \(p\), Theorem~\ref{mod-thm:kernel-input-geometry} gives
the Eichler--Shimura relation on \(J[2]\) in the form
\begin{equation}\label{mod-eq:kernel-eichler-shimura}
                  T_p=F_p+pF_p^{-1}=F_p+F_p^{-1},
\end{equation}
where \(F_p\) acts on geometric points by arithmetic Frobenius. Here \(J\)
has good reduction, the level character is trivial, and \(p\) is odd.
Let \(v\in V\) and let \(M\)
be the compositum of \(K\) and the fields of all \(G_{\mathbb Q}\)-conjugates
of \(v\). It is Galois. By Lemma~\ref{mod-lem:kernel-finite-test} and rationality
of \(T_p\), every such conjugate is killed by every good inert \(T_p\).
Chebotarev in \(K\mathbb Q(J[2])/\mathbb Q\) and
\eqref{mod-eq:kernel-eichler-shimura} show that, for each \(t\) outside
\(\operatorname{Gal}(M/K)\) in \(\operatorname{Gal}(M/\mathbb Q)\),
its square fixes \(K\) and every conjugate of \(v\). Hence \(t^2=1\).
Applying this also to \(t\alpha\), for
\(\alpha\in\operatorname{Gal}(M/K)\), shows that \(t\alpha t^{-1}=\alpha^{-1}\).
Thus inversion is an automorphism and \(\operatorname{Gal}(M/K)\) is
abelian. Complex conjugation belongs to this abelian group and equals its
own inverse, so it is central. It fixes \(v\), hence fixes the whole
orbit. Thus \(M\) is totally real.

\emph{The conductor of the orbit field.}
Both \(r\) and \(s\) exactly divide \(D\).
By Theorem~\ref{mod-thm:kernel-input-geometry}, \(J\) has semistable reduction
at each of them, and inertia on \(J[2]\) is tame cyclic with generator
\(\eta\) satisfying \((\eta-1)^2=0\).
In particular \(\eta^2=1\). Tame inertia stays cyclic in the compositum
with \(K\) and has order at most two there. Its image in \(K\) already
has order two, so \(M/K\) is unramified at both primes. There is good
reduction at all other odd primes. At \(2\), good reduction gives \(J[2]\)
a finite flat model over \(\mathbb Z_2\) killed by two. The dyadic bound
in Theorem~\ref{mod-thm:kernel-input-geometry} therefore makes the upper
ramification groups act trivially for \(u>1\). Upper groups are preserved under
unramified base change to \(K\) at \(2\) and pass to quotients. The
abelian extension \(M/K\) has conductor exponent at most two there.
Artin reciprocity and Lemma~\ref{mod-lem:kernel-ray-group} give \(M\subseteq E\).

Conversely, every element of \(\operatorname{Gal}(E/\mathbb Q)\) above
the nonidentity of \(\operatorname{Gal}(K/\mathbb Q)\) squares to one
by Lemma~\ref{mod-lem:kernel-ray-group}. Equation~\eqref{mod-eq:kernel-eichler-shimura}
therefore kills every point of \(J(E)[2]\) at every good inert prime.
Intersecting with \(U\) proves the equality.
\end{proof}

\begin{definition}\label{mod-def:kernel-character-spaces}
An element of \(\operatorname{Gal}(H/\mathbb Q)\) outside \(A\) is
called a \emph{reflection}. In the direct product of
Lemma~\ref{mod-lem:kernel-ray-group}, identify \(A\)
with the subgroup fixing \(L\), and let \(z\) generate the factor
\(\operatorname{Gal}(E/H)\). Put \(X=J(E)[2]\otimes_{\mathbb F_2}k\).
For a nontrivial character \(\psi:A\to k^\times\), write \(X_\psi\) for
the sum of the \(\psi\)- and \(\psi^{-1}\)-spaces in \(X\). Inflating
\(\psi\) to \(G_K\), put
\[
 \rho_\psi=\operatorname{Ind}_{G_K}^{G_{\mathbb Q}}\psi,\qquad
 \lambda_\psi(p)=\operatorname{tr}\rho_\psi(F_p)\quad(p\nmid 2D).
\]
We call \(\lambda_\psi=(\lambda_\psi(p))_{p\nmid 2D}\) its \emph{good
trace system}. For a module with commuting good Hecke operators, its
\(\lambda_\psi\)-eigenspace is the common kernel of the
\(T_p-\lambda_\psi(p)\). Its \(\lambda_\psi\)-primary space is their
simultaneous generalized eigenspace.
\end{definition}

\begin{lemma}\label{mod-lem:kernel-trace-spaces}
Let \(D=rs\equiv5\bmod8\), where \(r,s\ge7\) are distinct primes
congruent to \(3\bmod4\). Then \(V_0=J(L)[2]\cap U\), and
\[
 V\otimes_{\mathbb F_2} k=(V_0\otimes_{\mathbb F_2}k)
                  \ \oplus\!
                  \bigoplus_{\{\psi,\psi^{-1}\},\,\psi\ne1} X_\psi ,
\]
where the sum runs over nontrivial inverse pairs of characters of \(A\).
Their trace systems are distinct. Each \(X_\psi\) is the primary space
for its trace system in \(V\otimes k\), and its eigenspace is
\(\ker(z-1\mid X_\psi)\).
\end{lemma}

\begin{proof}
We compute the good operators over \(E\) and then locate the nontrivial
character spaces in the real Jacobian.

\emph{Hecke action on characters.}
The group \(A\) is abelian of odd order, so \(X\) is a direct sum of
character spaces. An element outside \(\operatorname{Gal}(E/K)\)
interchanges the spaces for \(\psi\) and \(\psi^{-1}\), which are distinct
if \(\psi\ne1\). At an inert prime \(T_p=0\) on \(X\).
At a split prime write \(F_p=\alpha z^j\) with \(\alpha\in A\) and
\(j\in\{0,1\}\). By \eqref{mod-eq:kernel-eichler-shimura},
\begin{equation}\label{mod-eq:kernel-trace-action}
        T_p|_{X_\psi}
          =\bigl(\psi(\alpha)+\psi(\alpha)^{-1}\bigr)z^j .
\end{equation}
On \(X^A=J(L)[2]\otimes k\) all good operators vanish. Chebotarev
realizes every \(\alpha z^j\) up to conjugacy. Taking \(j=0\) and using
linear independence of the characters of \(A\) distinguishes the sums
\(\psi+\psi^{-1}\), including from the zero function. For a nontrivial
pair take \(\alpha\) with \(\psi(\alpha)\ne1\) and \(j=1\). This gives
a nonzero scalar times \(z\). Since \((z-1)^2=0\), the operators in
\eqref{mod-eq:kernel-trace-action} have the stated generalized eigenvalues,
and a simultaneous eigenvector is exactly a \(z\)-fixed vector.

\emph{The real identity component.}
All points of \(J(E)[2]\) are real. Since \(D\) is odd and squarefree,
each component of \(X_0(D)(\mathbb R)\) contains a cusp by
Theorem~\ref{mod-thm:kernel-input-geometry}. Choose one cusp per component and a
base cusp \(c_0\). Their differences from \(c_0\) generate
\(J(\mathbb R)/J(\mathbb R)^0\). Indeed a real Picard point admits a real
divisor representative by rigidifying the line bundle at \(c_0\) and
applying Riemann--Roch after twisting by a multiple of \(c_0\).
Each real point of the divisor moves along its component to its cusp.
A conjugate pair moves to \(2c_0\) along a complex path and its
conjugate. The same path starting at a doubled real cusp shows that the
component group is killed by two.

At squarefree level there is one cusp for each denominator index
\(\gcd(b,D)\) of a primitive fraction \(a'/b\), since the numerator
parameter for index \(d\mid D\) is taken modulo \(\gcd(d,D/d)=1\).
The \(p+1\) terms \(pa'/b\) and \((a'+jb)/(pb)\), \(0\le j<p\),
have the same denominator index for \(p\nmid D\). Thus \(T_p\) multiplies
the cusp classes by \(p+1\) and kills the component group at every good
prime. For each nontrivial pair some good \(T_p\) is invertible on
\(X_\psi\) by \eqref{mod-eq:kernel-trace-action}. Its image in the component
group tensored with \(k\) is consequently zero. Thus \(X_\psi\subset
U\otimes k\). Proposition~\ref{mod-prop:kernel-inert-field} now gives the
direct sum, and Lemma~\ref{mod-lem:kernel-finite-test} identifies its part
annihilated by all good operators with \(V_0\otimes k\). Taking invariants
or intersections here commutes with extension of scalars.
\end{proof}

\subsection{The dihedral systems and the level structure}

For a prime \(p\) exactly dividing the level, write \(w_p\) for the
Atkin--Lehner involution.

\begin{theorem}[Dihedral forms and weight lowering]\label{mod-thm:kernel-input-modularity}
In the present field \(K\), a nontrivial odd-order character of its
ordinary ray group modulo \(2\mathcal O_K\) and its inverse give a
dihedral representation over \(\overline{\mathbb F}_2\). It has a primitive
weight-two realization of trivial character at its prime-to-two conductor
in the cases of conductor norm \(1\) and \(4\) \cite[\S2, cases (i),(ii)]{RT}.
In the unramified case it has a Katz weight-one realization at that level
\cite[Theorem~1]{WieseDih}. For a weight-two eigenform at odd level, the
ordinary residual local representation at two has unramified quotient
with Frobenius eigenvalue \(a_2\bmod2\). Irreducible dyadic restriction
implies \(a_2\bmod2=0\) \cite[Theorem~11]{KM}.
The old subspace at a prime exactly dividing the level is generated by
the two degeneracy images from the lower level \cite[\S1, p.~302]{RT}.
On the \(p\)-new part at such a prime with trivial character one has
\(U_p=-w_p\) \cite[Theorem~3(iii)]{AL70}; the Steinberg local description
at \(p\) is as in \cite[proof of Theorem~2.1]{Taylor} and
\cite[proof of Lemma~5.1]{Taylor20}.
At this odd level \(D\), which has a prime divisor \(3\bmod4\), the
weight-two lattice reduces to the trivial-diamond Katz space. A cusp form
there with zero odd coefficients has the expansion of a weight-one cusp
form after dividing its even indices by two, compatibly with the odd good
Hecke action \cite[Theorems~5.6 and~4.9]{Edix}. A normalized Katz
weight-one eigenform of odd level has residual representation unramified
at two \cite[Corollary~1.3]{Wiese1}.
\end{theorem}

\begin{lemma}\label{mod-lem:kernel-local-types}
Let \(D=rs\equiv5\bmod8\), where \(r,s\ge7\) are distinct primes
congruent to \(3\bmod4\), and let \(\psi:A\to k^\times\) be a nontrivial
character. Then \(\rho_\psi\)
is absolutely irreducible of prime-to-two conductor \(D\), and its good
trace system occurs in classical weight two with trivial character at
level \(D\). Every classical realization at this weight, level and
character is new at both \(r\) and \(s\). The following hold.
\begin{enumerate}[label=(\roman*)]
\item If \(\psi\) factors through \(C\), then \(\rho_\psi\) has a Katz
weight-one realization at level \(D\) with trivial character. It is
unramified at \(2\) with nonscalar Frobenius of repeated eigenvalue \(1\).
Every weight-two realization has \(a_2\equiv1\) at the chosen prime over two.
\item If \(\psi\) is ramified at \(2\), then the dyadic inertia characters
of \(\rho_\psi\) have order three and are interchanged by Frobenius.
Every weight-two realization has \(a_2\equiv0\) at that prime.
\end{enumerate}
\end{lemma}

\begin{proof}
We determine the conductor and the dyadic restriction of the induction,
then use these local data to identify its modular realizations.

\emph{The odd conductor.}
The two inducing lines have distinct \(A\)-characters and a reflection
interchanges them. This gives absolute irreducibility and determinant one.
Complex conjugation is trivial on \(H\), so the representation satisfies
the oddness condition \(\det\rho_\psi(c)=-1\) in characteristic two.
At each of \(r,s\) the inertia group in \(H/\mathbb Q\) has order two,
since it is unramified over \(K\), and its generator is a reflection.
It fixes a line and is tame. This gives conductor exponent one at each
prime. All other odd primes are unramified.

\emph{The dyadic representation.}
At \(2\) a Frobenius lift in \(\operatorname{Gal}(H/\mathbb Q)\) is a
reflection, since \(2\) is inert in \(K\). If \(\psi\) factors through
\(C\), the induced representation is unramified there and Frobenius
interchanges the lines. This involution is nonscalar with both
eigenvalues \(1\). Otherwise let \(F=K_2\), the unramified quadratic
extension of \(\mathbb Q_2\). In the decomposition group in \(H/\mathbb Q\),
inertia has order dividing three by \eqref{mod-eq:kernel-ray-sequence} and
local reciprocity. The quotient by inertia is generated by the
Frobenius reflection, of order two. Hence the image of \(G_F\) equals
that inertia. The character \(\psi|_{G_F}\) has image \(\mathbb F_4^\times\),
and the two inertia characters are the fundamental character of niveau
two and its square, in some order. Frobenius exchanges their distinct
lines, giving absolute irreducibility over \(G_{\mathbb Q_2}\).

\emph{Weight and new level.}
The inducing discriminant is odd. The conductor of \(\psi\) is the unit
ideal in case (i) and \(2\mathcal O_K\) in case (ii), of norm \(1\) and
\(4\), respectively. Theorem~\ref{mod-thm:kernel-input-modularity} therefore
gives a primitive weight-two form of trivial character at the prime-to-two
conductor \(D\) in both cases \cite[\S2, theorem on p.~307]{RT}. In
case (i) the induction is unramified at two, so the same theorem gives a
Katz weight-one realization. Its character is trivial by the determinant
calculation. In case (i) the unramified reflection fixes a line and acts
trivially on its quotient. This gives the ordinary filtration, with
Frobenius eigenvalue \(1\) on the unramified quotient. In case (ii) the
dyadic restriction is irreducible. The local description in
Theorem~\ref{mod-thm:kernel-input-modularity} thus gives \(a_2\bmod2=1\)
and \(a_2\bmod2=0\), respectively, for every weight-two lift
\cite[Theorem~11]{KM}.
Reduction uses the place and residue embedding defining \(\lambda_\psi\).

Every newform underlying a realization has this same residual
representation by its good characteristic polynomials, Chebotarev and
Brauer--Nesbitt. For \(p=r,s\), Theorem~\ref{mod-thm:kernel-input-modularity}
describes the \(p\)-old subspace by the images \(f(\tau)\) and \(f(p\tau)\)
from level \(D/p\). Both images give the good system of the underlying
primitive form of level dividing \(D/p\).
Its representation is unramified at \(p\), even after reduction.
Reflection inertia at both primes excludes every such old system.
\end{proof}

Write \(Y_i=J_i(D)(\overline{\mathbb Q})[2]\otimes_{\mathbb F_2} k\)
for \(i=0,1\), and let \(\Delta=(\mathbb Z/D\mathbb Z)^\times/\{\pm1\}\)
be the effective diamond group on \(X_1(D)\).

\begin{lemma}\label{mod-lem:kernel-diamond-invariants}
Let \(D=rs\equiv5\bmod8\), where \(r,s\ge7\) are distinct primes
congruent to \(3\bmod4\), and let \(\psi:A\to k^\times\) be a nontrivial
character. Then pullback along
\(\pi:X_1(D)\to X_0(D)\) identifies the \(\lambda_\psi\)-primary space of
\(Y_0\) with that of \(Y_1^\Delta\). It intertwines the good Hecke
operators, \(U_r,U_s\) and \(T_2\).
\end{lemma}

\begin{proof}
We bound the Galois constituents lost under pullback and exclude them
using the good characteristic polynomials. This gives the comparison for
the good algebra before either bad-prime eigenvalue has been imposed.

\emph{The kernel and cokernel of pullback.}
Kummer theory identifies \(Y_i\) with
\(H^1_{\mathrm{\acute et}}(X_i(D)_{\overline{\mathbb Q}},k)\), since
the mod-two Tate twist is trivial. Delete the cusps and elliptic points
of \(X_0(D)\) and their inverse images to obtain a finite \'etale
\(\Delta\)-torsor of geometrically connected curves \(O_1\to O_0\).
In geometric cohomology the five-term sequence is
\[
 0\longrightarrow H^1(\Delta,k)\longrightarrow H^1(O_0,k)
 \longrightarrow H^1(O_1,k)^\Delta\longrightarrow H^2(\Delta,k).
\]
The two group cohomology terms have trivial \(G_{\mathbb Q}\)-action,
since the diamond operators are rational. The map from proper to open
\(H^1\) is injective, and \(H^1(O_0,k)/Y_0\) embeds by residues into the
permutation module on the deleted base points. The squarefree cusps are
rational, their fields being
\(\mathbb Q(\zeta_{\gcd(d,D/d)})=\mathbb Q\) for \(d\mid D\).
An elliptic point over \(1728\) or \(0\) is defined over
\(\mathbb Q(i)\) or \(\mathbb Q(\sqrt{-3})\), respectively. Over
that field the extra automorphism is defined on a rational model of
the elliptic curve. At each prime dividing \(D\) an invariant cyclic
line is one of its distinct eigenlines, since \(r,s\ge7\), and Galois
over the indicated field preserves each such line. These permutation
modules therefore have only one-dimensional composition factors over
\(k\). The kernel of the proper pullback embeds in \(H^1(\Delta,k)\).
Its cokernel embeds in \(H^1(O_1,k)^\Delta/\operatorname{im}(Y_0)\),
which has successive subquotients of \(H^1(O_0,k)/Y_0\) and
\(H^2(\Delta,k)\). This bounds the constituents on both sides.

\emph{Exclusion on the given primary space.}
Pullback commutes with the good Hecke operators. Taking \(\Delta\)-invariants
commutes with extension of scalars to \(k\), since these invariants are
the common kernel of the operators \(\delta-1\) for \(\delta\in\Delta\).
Thus Theorem~\ref{mod-thm:kernel-input-geometry} gives
\(F_p^2-T_pF_p+p=0\) on \(Y_0\) and on all of \(Y_1^\Delta\) for every
good \(p\). Filter each \(\lambda_\psi\)-primary space by powers of the
ideal generated by the \(T_p-\lambda_\psi(p)\) for good \(p\).
On each successive quotient \(T_p=\lambda_\psi(p)\), and \(p=1\) in \(k\).
Hence \(F_p^2-\lambda_\psi(p)F_p+1=0\).
By Chebotarev the same identity holds for
every Galois element with its \(\rho_\psi\)-trace in place of
\(\lambda_\psi(p)\). A one-dimensional constituent \(\xi\) would then
give \(\xi(g)+\xi(g)^{-1}=\operatorname{tr}\rho_\psi(g)\) for all \(g\).
Brauer--Nesbitt would identify \(\xi\oplus\xi^{-1}\) with the absolutely
irreducible \(\rho_\psi\). Thus the kernel and cokernel have zero
\(\lambda_\psi\)-primary space. This proves the claimed isomorphism.

For the remaining equivariance, on the open moduli curves a cyclic
\(p\)-isogeny for \(p\nmid D\) transports a generator of the marked
subgroup to a generator of its image. For \(p\mid D\), the \(U_p\)
correspondence sums over the \(p\) kernels different from the marked
\(p\)-line. Each quotient again restricts to an isomorphism on the marked
subgroup, so the choices of generator correspond bijectively before and
after the isogeny. This gives commutation on divisors supported in the
common unramified open set, and hence on the Jacobians. It applies in
particular to \(p=2,r,s\).
\end{proof}

\begin{proposition}\label{mod-prop:kernel-missing-operators}
Let \(D=rs\equiv5\bmod8\), where \(r,s\ge7\) are distinct primes
congruent to \(3\bmod4\). Let \(\psi:A\to k^\times\) be a nontrivial
character, let \(\mathfrak m\) be the
kernel of \(\mathbb B\to k\) given by \(\lambda_\psi\), and write
\(\widehat{\mathbb B}_{\mathfrak m}\) for its completion and
\(\mathbb T_{\mathfrak m}=\mathbb T\otimes_{\mathbb B}
\widehat{\mathbb B}_{\mathfrak m}\). Then \(U_r,U_s\) belong to
\(\widehat{\mathbb B}_{\mathfrak m}\) and both have residue \(1\).
There is a unique full maximal ideal above \(\mathfrak m\), with residue
field \(\mathbb B/\mathfrak m\). If \(\psi\) is ramified at \(2\), then
\(\mathbb T_{\mathfrak m}=\widehat{\mathbb B}_{\mathfrak m}\).
\end{proposition}

\begin{proof}
At each bad prime we recover \(U_p\) from traces on the new subspace.
In the ramified dyadic case we recover \(T_2\) by descent of a Fourier
expansion to weight one.

\emph{The bad-prime operators.}
By Lemma~\ref{mod-lem:kernel-local-types}, the characteristic-zero component
over \(\mathfrak m\) consists of newforms of exact level \(D\). Realize
\(\widehat{\mathbb B}_{\mathfrak m}\) in the product of the integer rings
of their \(2\)-adic coefficient fields. It is closed, being finite over
\(\mathbb Z_2\). For such a newform \(f\) let \(\rho_f\) be its \(2\)-adic
representation. Every trace tuple
\(t(g)=(\operatorname{tr}\rho_f(g))_f\), for \(g\in G_{\mathbb Q}\), belongs to
\(\widehat{\mathbb B}_{\mathfrak m}\). Indeed \(t(F_\ell)=T_\ell\) for
good \(\ell\), and continuity and Chebotarev approximate \(t(g)\) by
these tuples modulo every power of two.

Fix \(p\in\{r,s\}\), a local arithmetic Frobenius lift \(F_p\), and
\(\eta\) in inertia whose residual image is a reflection. Since \(p\)
exactly divides the new level and the character is trivial, the Steinberg
description in Theorem~\ref{mod-thm:kernel-input-modularity} applies to
each \(f\). Its unramified quotient has Frobenius eigenvalue
\(a_p(f)=\pm1\). Inertia acts trivially on the quotient, and the
character on the subline is that of the quotient times the cyclotomic
character. Thus
\[
 N_f=\rho_f(\eta)-1,\qquad
                  \rho_f(F_p)N_f=p\,a_p(f)N_f .
\]
Choose \(\sigma\in G_K\) whose two residual eigenvalues are
\(y,y^{-1}\), with \(y\ne1\). The product \(\sigma\eta\) has reflection
image, so \(t(\sigma\eta)-t(\sigma)\) has residue \(y+y^{-1}\ne0\).
Tracing the displayed identity after multiplication by \(\rho_f(\sigma)\)
gives, simultaneously for all \(f\),
\[
 U_p=\frac{t(\sigma F_p\eta)-t(\sigma F_p)}
            {p\bigl(t(\sigma\eta)-t(\sigma)\bigr)}
       \ \in\widehat{\mathbb B}_{\mathfrak m}.
\]
The denominator is a unit and \(a_p(f)=\pm1\) gives residue \(1\).
This identity also holds on the localized Tate module of \(J\). Indeed
the characteristic-zero comparison with differentials gives the same
eigenvalues on both copies in cohomology, since on the \(p\)-new
trivial-character part \(U_p=-w_p\) by
Theorem~\ref{mod-thm:kernel-input-modularity}. The Tate lattice is torsion free, so the
identity passes to its reduction on \(Y_0\).

\emph{The refinement at two.}
The prime-power recursions give \(\mathbb T_{\mathfrak m}=
\widehat{\mathbb B}_{\mathfrak m}[T_2]\). Every maximal ideal above
\(\mathfrak m\) is a reduction of a characteristic-zero system, since
the finite Hecke algebra on this component is torsion free over
\(\mathbb Z_2\). Lemma~\ref{mod-lem:kernel-local-types} fixes the residue
of \(T_2\) in all such reductions, \(1\) in the ordinary case and \(0\)
in the ramified case. This determines the unique full refinement and
leaves the residue field equal to \(\mathbb B/\mathfrak m\).

\emph{The integral algebra in the ramified case.}
Assume that \(\psi\) is ramified at \(2\). We use the odd-coefficient
argument of \cite[\S3.3]{Taylor}, now that both \(U_r\) and \(U_s\) are
in \(\widehat{\mathbb B}_{\mathfrak m}\). If the algebra
\(\mathbb T_{\mathfrak m}/\mathfrak m\mathbb T_{\mathfrak m}\) had
dimension greater than one over \(\mathbb B/\mathfrak m\), it would have a
nonzero linear functional to \(k\), at the embedding specified by \(\psi\),
vanishing on \(1\). This functional kills the image of
\(\widehat{\mathbb B}_{\mathfrak m}\). Under \eqref{mod-eq:kernel-hecke-dual},
extended to \(\mathbb Z_2\) and projected to the local factor, it gives
a nonzero reduction \(g\) of a \(q\)-integral weight-two cusp form with
\(T_p g=\lambda_\psi(p)g\) at all good \(p\). Every \(T_j\) with \(j\)
odd belongs locally to the good algebra by the prime-power recursions
and the inclusion of \(U_r,U_s\). Thus \(a_j(g)=0\) for every odd \(j\).

Here \(D\ge5\) is odd and has a prime divisor congruent to \(3\bmod4\).
The integral comparison in Theorem~\ref{mod-thm:kernel-input-modularity}
places \(g\) in the trivial-diamond Katz space. Since its odd coefficients
vanish, the weight-lowering assertion of that theorem gives a weight-one
cusp form of trivial character with expansion
\(\sum_{j\ge1}a_{2j}(g)q^j\) and the same good eigenvalues.
These results apply over a finite
coefficient field containing the coefficients in question and hence over
\(k\). This weight-one form is nonzero. Its good eigenspace is stable
under the full commuting algebra, so it contains a simultaneous
eigenform. Its first coefficient is nonzero, since otherwise
\(a_j=a_1\circ T_j\) would give zero for every coefficient. Normalize
the form at this coefficient. By Theorem~\ref{mod-thm:kernel-input-modularity}
its representation is unramified at two, since \(D\) is odd. It has
determinant one and the same
good traces as \(\rho_\psi\). Chebotarev and Brauer--Nesbitt identify
their semisimplifications, contrary to the inertia of order three in
\(\rho_\psi\). Thus the quotient algebra has dimension one. Nakayama's
lemma applied to the finite \(\widehat{\mathbb B}_{\mathfrak m}\)-module
\(\mathbb T_{\mathfrak m}\) shows that \(1\) generates it. The resulting
identity for \(T_2\) acts on the Tate lattice by the same
characteristic-zero comparison, \(T_2\) being self-transpose at odd level.
\end{proof}

\subsection{Descent at two}

For the local classification let \(F\) denote the dyadic base field.
In Wiese's Situation~II at two, one localizes the \(2\)-divisible group
of \(J_1(N)\), for odd \(N\), at an ordinary maximal ideal of the full
weight-two Hecke algebra with irreducible residual representation.

\begin{theorem}[Dyadic group schemes and multiplicities]\label{mod-thm:kernel-input-dyadic}
Over the integers of an unramified dyadic field with perfect residue
field \(k_0\), finite flat group schemes killed by two admit the exact
contravariant height-one Breuil--Kisin description. Its modules are
finite free over \(k_0[[u]]\) with linearized Frobenius cokernel killed by
\(u\). Over the tower of compatible square roots of a uniformizer the
geometric points are computed by the Frobenius-equivariant homomorphisms
into \(\varprojlim_{x\mapsto x^2}\mathcal O_{\overline F}/2\)
\cite[Corollary~4.3]{Kim}\cite[Theorem~2.1(ii)]{Hattori}.
In the ordinary localization of Wiese's Situation~II, the connected
part is multiplicative, its quotient is \'etale, and on the connected
two-torsion arithmetic Frobenius acts by \(T_2^{-1}\)
\cite[Theorems~2.1(a) and~3.1]{Wiese07}. For an absolutely irreducible
ordinary system at odd level with a Katz weight-one realization and
nonscalar Frobenius at two with repeated eigenvalue, the full
multiplicity is one and the multiplicity with \(T_2\) omitted is two
\cite[Proposition~4.1 and pp.~77--79]{Wiese07}. For a weight-two system
at odd level with absolutely irreducible residual representation ramified
at two, the full multiplicity at residue characteristic two is one
\cite[Theorem~1.2(2)]{KW}.
\end{theorem}

On \(X_\psi\) the endomorphism \(z-1\) is the only possible source of
generalized eigenvectors by \eqref{mod-eq:kernel-trace-action}. For the
characters ramified at two we need the following local obstruction.

\begin{lemma}\label{mod-lem:kernel-flat-obstruction}
Let \(F/\mathbb Q_2\) be unramified of degree two, and let
\(\theta:G_F\to\mathbb F_4^\times\) be nontrivial on inertia. Suppose
\(b\in\mathcal O_F^\times\) and \(F(\sqrt b)/F\) is a ramified quadratic
extension. Write
\(c_b:G_F\to\mathbb F_2\) for its additive character. For a nonzero
endomorphism \(N\) of \(\mathbb F_4^2\) with \(N^2=0\), the representation
\[
                 g\longmapsto \theta(g)(1+c_b(g)N)
\]
admits no finite flat commutative model over \(\mathcal O_F\) killed by
two with \(\mathbb F_4\)-action.
\end{lemma}

\begin{proof}
The tame character determines the two exponents of Frobenius in a
height-one Breuil--Kisin module. We solve the resulting Frobenius
equations on an extension and compare the field fixing its points with
\(F(\sqrt b)\).

\emph{The two character factors.}
Write \(\kappa=\mathcal O_F/2\) and \(\mathbf f=\mathbb F_4\) for the
coefficient field. Set \(S=\kappa[[u]]\), with Frobenius \(\varphi\)
given by squaring. Fix compatible square roots at each stage of the tower
\(\pi_0=2,\ \pi_{j+1}^2=\pi_j\), and put \(F_\infty=\bigcup_j F(\pi_j)\).
Here \(F\) is unramified with perfect residue field. By
Theorem~\ref{mod-thm:kernel-input-dyadic} a finite flat model killed by two
therefore gives, contravariantly and exactly, a finite free \(S\)-module
\(\mathfrak M\) with semilinear \(\varphi\). Its linearization has
cokernel killed by \(u\), since the Eisenstein polynomial of \(2\)
reduces to \(u\). A module of rank \(d'\) has \(2^{d'}\) geometric points.
On \(G_{F_\infty}\) the point functor of that theorem is
\[
 \operatorname{Hom}_{S,\varphi}(\mathfrak M,R),\qquad
 R=\varprojlim_{x\mapsto x^2}\mathcal O_{\overline F}/2,\qquad
 u\longmapsto(\pi_j\bmod2)_j .
\]
Here \(R\) is a complete valuation ring of characteristic two. The
identification of points is functorial for coefficient endomorphisms.

Suppose a model exists. The schematic closure of the generic line
\(\ker N\) is finite flat, since its coordinate ring is a finite
torsion-free quotient over the valuation ring. The quotient group
scheme is finite flat as well. Both inherit the \(\mathbf f\)-action and
have point character \(\theta\). The associated module is therefore an
extension of the two character modules, in reversed order. On all three
modules the idempotents of \(\kappa\otimes_{\mathbb F_2}\mathbf f
\simeq\kappa\times\kappa\) give components with indices \(0,1\), where
\(0\) denotes the identity embedding of \(\mathbf f\) in \(\kappa\).
Frobenius interchanges the components and its linearization is invertible
after inverting \(u\). Thus each character factor, of total rank two,
has component ranks one and one.

\emph{Tame inertia determines the exponents.}
On a character module take generators \(e_i\) of the two components.
For \(i=0,1\) the height condition gives
\[
 \varphi(e_i)=u^{\nu_i}b_i(u)e_{1-i},\quad
 b_i(u)\in S^\times,\quad \nu_i\in\{0,1\}.
\]
If \(x\) is the value on \(e_0\) of a nonzero point functional, then
\[
 x^4=u^d B(u)x,\qquad d=2\nu_0+\nu_1,\qquad
 B(u)=b_0(u)^2 b_1(u)\in S^\times .
\]
The value \(x\) determines the value on \(e_1\) by the first Frobenius
equation, so \(x\ne0\). Fix a cube root \(u^{1/3}\) in \(R\). We have
\(x=u^{d/3}v\), with \(v^3=B(u)\). All such units \(v\) belong to
\(\overline\kappa[[u]]^\times\) inside \(R\), since every nonzero
constant term has three simple cube roots in \(\overline\kappa\) and
each lifts uniquely.

Put \(F_*=F^{\mathrm{nr}}F_\infty\), where \(F^{\mathrm{nr}}\) is the
maximal unramified extension in \(\overline F\). The group \(G_{F_*}\)
fixes \(\overline\kappa[[u]]\), since it fixes the constants and \(u\).
Its extension \(F_*'=F_*(2^{1/3})\) is cyclic cubic,
since \(\mu_3\subset F\) and the value group of \(F_*\), normalized
by \(v_F(2)=1\), is \(\mathbb Z[1/2]\). We may choose \(u^{1/3}\) from
compatible cube roots of the \(\pi_j\) in \(F_*'\). Indeed
\(\gcd(3,2^j)=1\) expresses \(2^{1/(3\cdot 2^j)}\) as a product of
integral powers of \(2^{1/3}\) and \(\pi_j\), up to a cube root of unity.
A lift of a generator of this cubic group multiplies \(u^{1/3}\) by a
primitive cube root \(\omega\). On \(x\) its eigenvalue is \(\omega^d\).
Evaluation at \(e_0\) uses the identity embedding
of \(\mathbf f\), so this eigenvalue gives the character \(\theta\)
on that lift. The restriction of \(\theta\) to \(G_{F_*}\) still has
order three, since \(F_*/F^{\mathrm{nr}}\) is a union of extensions of
two-power degree. Thus \(d\in\{1,2\}\). Both factors have the same
\(\theta\), so the value on the same lift gives the same \(d\) and
therefore the same \((\nu_0,\nu_1)\).

\emph{The points of the extension.}
Take bases of the two components of the extension adapted to submodule
and quotient. In these bases the matrix \(\Phi_i\) from component \(i\)
to component \(1-i\) satisfies
\[
 \Phi_i=\begin{pmatrix}u^{\nu_i}v_i & h_i\\0&u^{\nu_i}v'_i\end{pmatrix},
 \qquad
 (u\Phi_i^{-1})_{12}=
     -\frac{u h_i}{u^{2\nu_i}v_i v'_i},
 \qquad v_i,v'_i\in S^\times,\quad h_i\in S.
\]
The height condition puts \(u\Phi_i^{-1}\) in \(\mathrm M_2(S)\), so
\(u\mid h_i\) when \(\nu_i=1\). Thus \(\Phi_i=u^{\nu_i}B_i\) with
\(B_i\in\mathrm{GL}_2(S)\). The two values \(\boldsymbol{x}\) of a
point functional on the component of index zero then satisfy
\begin{equation}\label{mod-eq:kernel-flat-frobenius}
           \boldsymbol{x}^{[4]}=u^d Q(u)\boldsymbol{x},
           \qquad Q(u)\in\mathrm{GL}_2(S)\ \text{triangular},
\end{equation}
by applying Frobenius twice. Brackets denote entrywise powers.

There is a matrix \(\Xi_0\in\mathrm{GL}_2(\overline\kappa)\) with
\(\Xi_0^{[4]}=Q(0)\Xi_0\). In one column take a nonzero solution for the
decoupled coordinate of the triangular system, then solve
\(Y^4-\beta Y=\gamma\) for the other, with \(\beta\ne0\).
In a second column set the decoupled coordinate to zero and take a
nonzero homogeneous solution for the other. The columns are independent.
Lift \(\Xi_0\) to a matrix \(\Xi(u)\) with \(\Xi(u)^{[4]}=Q(u)\Xi(u)\) over
\(\overline\kappa[[u]]\). At degree \(j>0\) the left side uses only a
previous coefficient, of index \(j/4\) if \(4\mid j\), while the unknown
coefficient on the right is multiplied by \(Q(0)\). This recursively
gives an invertible \(\Xi(u)\). Multiplying a solution of
\eqref{mod-eq:kernel-flat-frobenius} by \((u^{d/3}\Xi(u))^{-1}\)
in \(\operatorname{Frac}(R)\) gives a vector fixed by fourth power.
Its entries belong to \(\mathbb F_4\). Thus \(G_{F_*'}\) fixes
\(\boldsymbol{x}\) for every point. The values on the other component
are determined by \(\Phi_0\) after inverting \(u\), so this group fixes
every point of the extension.

\emph{The ramified quadratic character survives.}
The element \(\sqrt b\) does not belong to \(F^{\mathrm{nr}}\).
If it first appeared on passing from \(F^{\mathrm{nr}}(\pi_j)\) to
\(F^{\mathrm{nr}}(\pi_{j+1})\), the squareclasses of \(b\) and \(\pi_j\)
would agree in \(F^{\mathrm{nr}}(\pi_j)\). Their normalized valuations
are respectively zero and one. Thus \(\sqrt b\notin F_*\), and adjoining
the cubic \(2^{1/3}\) leaves \(c_b\) nontrivial. Some \(g\in G_{F_*'}\)
therefore has \(c_b(g)=1\). The calculation on the character factors
gave \(\theta(g)=1\) on this group. Its action \(1+N\) contradicts the
pointwise trivial action just proved.
\end{proof}

\begin{proposition}\label{mod-prop:kernel-dyadic-descent}
Let \(D=rs\equiv5\bmod8\), where \(r,s\ge7\) are distinct primes
congruent to \(3\bmod4\), and let \(\psi:A\to k^\times\) be a nontrivial
character.
Then \(z\) fixes \(X_\psi\) pointwise. In particular
\(X_\psi\subseteq J(H)[2]\otimes k\).
\end{proposition}

\begin{proof}
For an ordinary character we put the image of \(z-1\) in the connected
part of an ordinary \(2\)-divisible group. For a character ramified at
two, a nonzero image would give the extension excluded by
Lemma~\ref{mod-lem:kernel-flat-obstruction}.

\emph{Ordinary characters.}
Suppose \(\psi\) factors through \(C\). In
\(\operatorname{Gal}(E/\mathbb Q)\) dyadic inertia contains \(z\). Indeed
the quadratic field \(\mathbb Q(\sqrt r)\) is ramified at \(2\), while
inertia in \(H/\mathbb Q\) lies in the odd group \(A\). Take an
inertia element acting nontrivially on \(\sqrt r\) and raise it to the
odd order of its restriction to \(H\). The resulting dyadic inertia
element \(\tau\) has image \(z\).

Put \(W=(z-1)X_\psi\). Centrality of \(z\) makes \(W\) Galois stable,
and \((z-1)^2=0\) makes it \(z\)-fixed. As a \(G_{\mathbb Q}\)-module
it is a direct sum of copies of \(\rho_\psi\). In fact a basis of its
\(\psi\)-space and the image of this basis under any reflection form
bases of the two opposite character spaces, and each paired set of
vectors spans one induced copy. Every good operator acts on \(W\) by
its trace by Lemma~\ref{mod-lem:kernel-trace-spaces}. Moreover all rational
Hecke correspondences preserve \(J(E)[2]\) and commute with the Galois
action, so \(W\) is stable under \(T_2,U_r,U_s\).

If \(W\ne0\), its pullback to \(Y_1\) is nonzero by
Lemma~\ref{mod-lem:kernel-diamond-invariants}. This pullback is stable under
the full Hecke algebra, with trivial diamonds, and lies in
\((\tau-1)Y_1\) by equivariance. Its \(T_2\)-action is invertible by
Lemma~\ref{mod-lem:kernel-local-types} and
Proposition~\ref{mod-prop:kernel-missing-operators}. A simultaneous full
eigenspace in this image is Galois stable and contains a copy of
\(\rho_\psi\). Let \(\mathcal G\) be the summand of the \(2\)-divisible
group of \(J_1(D)\) at its full maximal ideal. The local idempotent
commutes with \(\tau\). Applying it to preimages under \(\tau-1\)
puts this copy in \((\tau-1)\mathcal G[2](\overline{\mathbb Q}_2)
\otimes k\).

The weight is two, \(2\nmid D\), the full ideal is ordinary, and
\(\rho_\psi\) is absolutely irreducible. Thus this summand of \(J_1(D)\)
satisfies Wiese's Situation~II, and Theorem~\ref{mod-thm:kernel-input-dyadic}
gives a Hecke-stable sequence over \(\mathbb Z_2\)
\[
       0\longrightarrow\mathcal G^0\longrightarrow\mathcal G
                     \longrightarrow\mathcal G^{\mathrm{et}}
                     \longrightarrow0
\]
with \(\mathcal G^0\) multiplicative and \(\mathcal G^{\mathrm{et}}\)
\'etale. Inertia acts trivially on the
\'etale quotient, so the copy lies in \(\mathcal G^0[2]\otimes k\).
On the geometric points of \(\mathcal G^0[2]\), arithmetic Frobenius
acts by \(T_2^{-1}\) by the Frobenius assertion of the same theorem,
since \(\zeta_2=-1\) is rational. It therefore acts by a scalar on the full
eigenspace in this connected part. On \(\rho_\psi\) it is a nonscalar
reflection by Lemma~\ref{mod-lem:kernel-local-types}. This contradiction
proves \(W=0\).

\emph{Characters with cubic inertia.}
Suppose \(\psi\) is ramified at \(2\) and put \(F=K_2\).
By the decomposition group calculation in
Lemma~\ref{mod-lem:kernel-local-types}, the character
\(\theta=\psi|_{G_F}\) takes values in \(\mathbb F_4^\times\) and is
nontrivial on inertia. The other projection of \(G_F\) in
\(\operatorname{Gal}(E/\mathbb Q)\) cuts out \(F(\sqrt r)/F\), a ramified
quadratic extension generated by a square root of a unit. Thus \(g\in
G_F\) acts on the \(\psi\)-space of \(X_\psi\) as
\(\theta(g)z^{c_r(g)}\).

If \(z-1\) acted nontrivially on \(X_\psi\), it would do so on the
\(\psi\)-space because it commutes with a reflection interchanging the
two spaces. Choose \(w\) there with \(w'=(z-1)w\ne0\). These vectors are
independent, since \((z-1)w'=0\). Over a finite coefficient field
\(\mathbf f'\subset k\) containing their coordinates and \(\mathbb F_4\),
take the \(\mathbb F_4\)-span of \(w,w'\). It is \(G_F\)-stable, with
action \(\theta(g)(1+c_r(g)N)\), where \(Nw=w'\) and \(Nw'=0\).
The good reduction of \(J\) at \(2\) supplies a finite flat model of
\(J[2]\otimes_{\mathbb F_2}\mathbf f'\) over \(\mathcal O_F\), namely
a product of \([\mathbf f':\mathbb F_2]\) copies of \(J[2]\), with
the coefficient action given by the matrices of multiplication on
\(\mathbf f'\). The schematic closure of the indicated span is finite
flat and inherits its \(\mathbb F_4\)-action, since all coefficient maps
preserving the generic subgroup preserve its closure. This contradicts
Lemma~\ref{mod-lem:kernel-flat-obstruction} with \(b=r\). Thus \(z=1\) also
on the ramified pairs. The fixed field of \(z\) in \(E\) is \(H\).
\end{proof}

\subsection{Eigenspace multiplicities}

\begin{proof}[Proof of Theorem~\ref{mod-thm:introduction-main}]
Lemma~\ref{mod-lem:kernel-trace-spaces} and
Proposition~\ref{mod-prop:kernel-dyadic-descent} give scalar action on each
\(X_\psi\), and all good operators are zero on \(V_0\). This proves
simultaneous semisimplicity. To compute the dimensions we identify the
good eigenspaces in \(Y_0\) at the two dyadic types and then count their
inverse pairs.

\emph{Ordinary multiplicity.}
Fix a nontrivial character \(\psi\) factoring through \(C\), and take a
normalized classical lift at level \(D\) from
Lemma~\ref{mod-lem:kernel-local-types}. Regard it also as a form on
\(\Gamma_1(D)\). On \(Y_0\) its good eigenvalues already prescribe
\(U_r=U_s=1\) by Proposition~\ref{mod-prop:kernel-missing-operators}.
In \(Y_1\) let \(\mathfrak n\) be the full ideal of the lift above two,
and \(\mathfrak n^{(2)}\) its contraction to the Hecke algebra retaining
all odd operators and all diamonds. The added residues are \(1\) for the
diamonds, for \(U_r,U_s\), and for \(T_2\), so both residue fields
equal the good trace field. Fix its embedding into \(k\) giving
\(\lambda_\psi\).

By Lemma~\ref{mod-lem:kernel-diamond-invariants}, pullback identifies the
genuine good eigenspace in \(Y_0\) with the geometric
\(\mathfrak n^{(2)}\)-eigenspace in \(Y_1\) at this embedding. Indeed
the pullback imposes all those odd eigenvalues and the trivial diamonds.
Conversely these diamonds place the whole contracted eigenspace in
\(Y_1^\Delta\), where the localized pullback is an isomorphism. The only
possible \(T_2\)-residue on this space is \(1\), so it belongs to the
full ordinary local factor for \(\mathfrak n\).

In Wiese's Situation~II the level is prime to \(2\), the full ideal is
ordinary, and the residual representation is absolutely irreducible.
Here the Katz weight-one realization has level \(D\) and Frobenius at
two is nonscalar with repeated eigenvalue \(1\).
Theorem~\ref{mod-thm:kernel-input-dyadic} gives multiplicity one for
\(\mathfrak n\) and two for \(\mathfrak n^{(2)}\). In Wiese's
description the eigentorsion with \(T_2\) omitted is a direct sum
of two copies of \(\rho_\psi\), since the inverse diamond twist is
trivial \cite[Proposition~4.1, Lemma~4.3, Theorem~4.4 and
Corollary~4.5]{Wiese07}. Its dimension at the chosen embedding is four.

\emph{Ramified multiplicity.}
Let \(\psi\) be ramified at \(2\) and use its classical weight-two lift
at level \(D\). On \(Y_0\) the good eigenspace already imposes \(U_r\),
\(U_s\) and \(T_2\), since the full and good completed algebras agree
by Proposition~\ref{mod-prop:kernel-missing-operators}. The residues are
\(1,1,0\), respectively. Pullback therefore identifies this good
eigenspace with the full eigenspace of the lift in \(Y_1\) at the chosen
embedding. As in the ordinary case, every vector in that full eigenspace
has trivial diamonds and thus comes from \(Y_0\) by
Lemma~\ref{mod-lem:kernel-diamond-invariants}. The weight and residue
characteristic both equal two, \(2\nmid D\), and \(\rho_\psi\) is
absolutely irreducible and ramified at \(2\). The ramified case of
Theorem~\ref{mod-thm:kernel-input-dyadic} gives full multiplicity one, so
this space is a copy of \(\rho_\psi\) of dimension two.

\emph{Counting the characters.}
In both cases the genuine good eigenspace just computed is a sum of
copies of \(\rho_\psi\). Hence it is fixed by \(G_H\) and belongs to
\(J(H)[2]\otimes k\). Its \(A\)-characters put it in \(X_\psi\).
Conversely every vector of \(X_\psi\) is a genuine good eigenvector by
Proposition~\ref{mod-prop:kernel-dyadic-descent}. Each geometric inverse
pair therefore contributes four or two according to its dyadic type.
Summing these dimensions over the distinct pairs gives
\(\dim_k(V\otimes k)-\dim_k(V_0\otimes k)=n-a\).

The \(h-1\) nontrivial characters of \(C\) give \((h-1)/2\) inverse
pairs. Exactly \(|C[5]|-1\) characters have order five, by the cyclic
decomposition of \(C\). Every order-five character of \(A\) factors
through \(C\), since the kernel in \eqref{mod-eq:kernel-ray-sequence} has
order dividing three. The two corresponding dimension counts are
\(2(h-1)\) and \(2(|C[5]|-1)\). By Lemma~\ref{mod-lem:kernel-ray-group}
there are \(|A|-h=2eh\) characters ramified at two, hence \(eh\)
further pairs. Each contributes two. The trivial \(A\)-part contributes
exactly \(a\) by Lemma~\ref{mod-lem:kernel-trace-spaces}. Adding the three
contributions gives \(n-a=2(h-1)+2eh\). Finally \(n-a+2=2(1+e)h\),
with \(h\) odd and \(2(1+e)\) equal to two or four.
\end{proof}

\paragraph{Consequences for class number one.}
In the weight-one family, \(h=1\) exactly when the selected algebra
vanishes. In the two-prime mod-two family the equivalent condition
is \(n-a\in\{0,2\}\), since the odd part of \(n-a+2\) equals \(h\)
and \(n-a+2=2(1+e)h\). Neither criterion estimates how often this
occurs as \(D\) varies.

\section*{Acknowledgements}
This work was developed with assistance from Pharos, an AI agent system
for mathematical research built on Rethlas~\cite{Ju+26} and Danus.
The system contributed to the mathematical arguments and the
preparation of the manuscript.


\begin{thebibliography}{99}
\addcontentsline{toc}{section}{References}
\raggedright
\small
\bibitem{cl} P. Charollois and Y. Li, \emph{Harmonic Maass forms associated
to real quadratic fields}, arXiv:1612.03351.

\bibitem{duke} W. Duke, \emph{The dimension of the space of cusp forms of
weight one}, Int. Math. Res. Not. (1995), no.~2, 99--109.

\bibitem{ds} P. Deligne and J.-P. Serre, \emph{Formes modulaires de poids 1},
Ann. Sci. \'Ecole Norm. Sup. (4) 7 (1974), 507--530.

\bibitem{buz} K. Buzzard, \emph{Computing weight one modular forms over
\(\mathbb C\) and \(\overline{\mathbb F}_p\)}, arXiv:1205.5077.

\bibitem{roh} D. E. Rohrlich, \emph{Quaternionic Artin representations and nontraditional arithmetic statistics},
\url{https://doi.org/10.1090/tran/7862}.

\bibitem{best} A. J. Best et al., \emph{Computing classical modular forms}, arXiv:2002.04717.

\bibitem{lmfdb} The LMFDB Collaboration, \emph{Newform orbit 3387.1.c.f},
\url{https://www.lmfdb.org/ModularForm/GL2/Q/holomorphic/3387/1/c/f/}.

\bibitem{pw} S. Perlis and G. L. Walker, \emph{Abelian group algebras of finite order},
Trans. Amer. Math. Soc. 68 (1950), 420--426.

\bibitem{RT} D. E. Rohrlich and J. B. Tunnell, \emph{An elementary case of Serre's conjecture}, Pacific J. Math. (1997), \url{https://doi.org/10.2140/pjm.1997.181.299}.

\bibitem{WieseDih} Gabor Wiese, \emph{Dihedral Galois representations and Katz modular forms}, 2004, arXiv:math/0402163.

\bibitem{KM} Kiran Kedlaya, Anna Medvedovsky, \emph{Mod-2 dihedral Galois representations of prime conductor}, 2018, arXiv:1806.04653.

\bibitem{Taylor20} Noah Taylor, \emph{On Seven Conjectures of Kedlaya and Medvedovsky}, 2020, arXiv:2001.01814.

\bibitem{Purkait14} Soma Purkait, \emph{Explicit application of Waldspurger's theorem}, 2014, arXiv:1208.4329.

\bibitem{Wiese07} Gabor Wiese, \emph{Multiplicities of Galois representations of weight one}, Algebra Number Theory 1 (2007), 67--85, \url{https://doi.org/10.2140/ant.2007.1.67}.

\bibitem{DR} Pierre Deligne, Michael Rapoport, \emph{Les schémas de modules de courbes elliptiques}, 1973.

\bibitem{BK14} Armand Brumer, Kenneth Kramer, \emph{Paramodular Abelian Varieties of Odd Conductor}, 2014, arXiv:1004.4699.

\bibitem{Snowden} Andrew Snowden, \emph{Real components of modular curves}, 2011, arXiv:1108.3131.

\bibitem{AL70} A. O. L. Atkin, J. Lehner, \emph{Hecke operators on \(\Gamma_0(m)\)}, 1970.

\bibitem{Taylor} Noah Taylor, \emph{The index of \(\mathbb T^{\rm an}\) in \(\mathbb T\)}, 2021, arXiv:2103.00649.

\bibitem{Edix} Bas Edixhoven, \emph{Comparison of integral structures on spaces of modular forms of weight two, and computation of spaces of forms mod 2 of weight one}, 2006, arXiv:math/0312019.

\bibitem{Wiese1} Gabor Wiese, \emph{On Galois representations of weight one}, 2014, arXiv:1102.2302.

\bibitem{DLR} Henri Darmon, Alan Lauder, and Victor Rotger,
\emph{Overconvergent generalised eigenforms of weight one and class fields
of real quadratic fields}, Adv. Math. 283 (2015), 130--142,
\url{https://doi.org/10.1016/j.aim.2015.07.007}.

\bibitem{DM} Shaunak V. Deo and Anna Medvedovsky,
\emph{Mod-2 Hecke algebras of level 3 and 5}, Selecta Math. (N.S.) 30
(2024), no. 5, Paper No. 90,
\url{https://doi.org/10.1007/s00029-024-00961-3}.

\bibitem{Kim} Wansu Kim, \emph{The classification of p-divisible groups over 2-adic discrete valuation rings}, 2012.

\bibitem{Hattori} Shin Hattori, \emph{On lower ramification subgroups and canonical subgroups}, 2012, arXiv:1208.5326.

\bibitem{KW} Lloyd Kilford, Gabor Wiese, \emph{On the failure of the Gorenstein property for Hecke algebras of prime weight}, 2008, arXiv:math/0612317.

\bibitem{Ju+26} H. Ju et al., \emph{Automated Conjecture Resolution with Formal Verification}, arXiv:2604.03789.
\end{thebibliography}
\end{document}